\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[margin=1.02in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage[bookmarksnumbered=true]{hyperref}
\hypersetup{hidelinks,pdfauthor={Cetin Hakimoglu-Brown},pdftitle={Radial isolation and finiteness of Nahm sums in fixed rank}}
\newtheorem{theorem}{Theorem}
\newtheorem*{curvecriterion}{Theorem A}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathbb G_m}
\newcommand{\Qb}{\overline{\mathbb Q}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\eps}{\varepsilon}
\newcommand{\F}{\mathbb F}
\newcommand{\dl}{\mathrm d\log}
\newcommand{\dd}{\mathrm d}
\newcommand{\cU}{\mathcal U}
\newcommand{\cR}{\mathcal R}

\newcommand{\Li}{\operatorname{Li}_2}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\title{\large\bfseries Radial isolation and finiteness of Nahm sums in fixed rank}
\author{Cetin Hakimoglu-Brown}
\date{\normalsize 15 December 2026}
\begin{document}
\maketitle
\thispagestyle{empty}
\begin{abstract}
For each rank $n$ we give a terminating algorithm that produces a
finite list containing every modular Nahm triple whose positive
point has multiplicatively independent coordinates. We assume no
bound on the sizes or denominators of the matrix entries. Using a
congruence at order $p-2$ and two Wronskians on an algebraic
curve, we obtain a computable order at which the radial equations
isolate every such point and bound its degree in terms of $n$. We also prove an effective
height bound for all positive Nahm points of rank $n$, without
assuming modularity or independence. In rank three a nonisolated
positive point lies on at most three branches of the full radial
fibre, each a line in twist coordinates. We exhibit integral
rank-three matrices $A_k$ with Nahm fields of degree $k$ for
which three families of shifts preserve a line at every order.
An exponentially small oscillating term excludes modularity for
every rational shift when $k\ge3$. We classify the modular shifts for $k=2$ and give an
indecomposable modular example of degree sixteen in rank four.
\end{abstract}

\section{The finiteness problem}
Which rational triples $(A,b,c)$ give modular Nahm sums? Even at
fixed rank the answer can include infinite families. We prove that in any infinite
set of distinct modular triples of fixed rank, all but finitely many
have a positive Nahm point with multiplicatively dependent coordinates.
Our proof gives an algorithm to list candidates for the exceptions.

Nahm's conjecture \cite{nahmref,zagier} concerns the matrices $A$
that admit some modular choice of $b,c$. In the formulation of
Vlasenko and Zwegers \cite[Section~4]{vz}, such shifts should exist
precisely when $\sum_i[z_i]$ is torsion in the Bloch group for
every solution $z$ of the associated algebraic equations. The same
authors showed that this requirement can fail for a modular sum. For the distinguished solution $x\in(0,1)^n$,
Calegari, Garoufalidis and Zagier proved that modularity forces
$\sum_i[x_i]$ to be torsion in the Bloch group of $\Q(x)$
\cite[Theorem~7.5]{cgz}. We ask how far the higher coefficients
of the radial expansion alone constrain this point.

In rank one, Zagier obtained the seven modular triples, extending
Terhoeven's work on zero linear shift
\cite[pp.~56--57]{zagier}, \cite[Theorem~3.3]{vz}.
For rational symmetric matrices of rank two, the preprint
\cite{ranktwo} gives a classification. Up to permutation the list
consists of Zagier's examples, the additions of Vlasenko and
Zwegers \cite{zagier,vz}, and products
of rank-one sums. In rank three, Wang proved modularity for the
remaining examples on Zagier's list \cite{wang}, and Cao and Wang
constructed further examples by lifting rank-two sums and taking
duals \cite{cao}. The argument below uses no lower-rank classification.

Let $A$ be a rational symmetric positive definite matrix of size $n$,
$b\in\Q^n$ and $c\in\Q$. Put $q=e^{2\pi i\tau}$, $\Im\tau>0$, and
\[
 f_{A,b,c}(\tau)=
 \sum_{\nu\in\Z_{\ge0}^n}
 \frac{q^{\nu^t A\nu/2+b^t\nu+c}}{\prod_i(q)_{\nu_i}},
 \qquad (q)_j=\prod_{k=1}^j(1-q^k).
\]
Here $q^\gamma=e^{2\pi i\gamma\tau}$ and, more generally, we write
$(u;q)_m=\prod_{l=0}^{m-1}(1-uq^l)$, allowing $m=\infty$.
We call the data modular if $f$ is a modular function of weight zero
on a finite-index subgroup of $\mathrm{SL}_2(\Z)$, meromorphic at the
cusps. The positive point $x$ and its space of relations are given by
\begin{equation}\label{nahm}
  1-x_i=\prod_j x_j^{A_{ij}},\qquad 0<x_i<1,\qquad
  L_x=\{u\in\Q^n:u^t\log x=0\}.
\end{equation}
All powers here are positive real powers. We say that $x$ is
independent if $L_x=0$. This concerns the $n$ coordinates $x_i$.
The $2n$ numbers $x_i,1-x_i$ already satisfy \eqref{nahm}.

\begin{theorem}\label{fin}
For each $n$ there is an algorithm producing a finite list of rational
triples containing every modular $(A,b,c)$ of rank $n$ with independent
positive point. In particular the joint degrees $[\Q(x):\Q]$ of these
points have a computable upper bound depending only on $n$.
\end{theorem}

The algorithm gives a finite set of candidates. Quantifier elimination makes
the algorithm impractical even for modest ranks. Deciding which
candidates are modular remains a separate problem. The independence hypothesis is essential. For example,
in rank two the forms $ij+\rho(i-j)^2/2$ with rational $\rho>1/2$
all have point $(1/2,1/2)$. Grouping the summands by $i-j=m$ and using the Durfee
rectangle identity gives
\[
 q^{-1/24}\sum_{i,j\ge0}
 \frac{q^{ij+\rho(i-j)^2/2}}{(q)_i(q)_j}
 =\frac{\sum_{m\in\Z}q^{\rho m^2/2}}{\eta(\tau)}.
\]
Here $\eta$ denotes the Dedekind eta function. The right side is
modular for every such $\rho$.

\subsection{A uniform height bound}
The arithmetic part of the proof applies to the entire set of
positive solutions of \eqref{nahm}. Write $h$ for the absolute
logarithmic Weil height.

\medskip\noindent
\textbf{Height theorem (Theorem~\ref{main}).}
\emph{For each $n$ there is an effectively computable constant $H_n$
such that}
\[
 h([1:x_1:\cdots:x_n:1-x_1:\cdots:1-x_n])\le H_n
\]
\emph{for every rational symmetric positive definite $A$ of size $n$.
Given $n$ and $d$, one can list all such points of joint degree
at most $d$ and determine the rational affine equations on $A$
for each point.}

\medskip
Neither modularity nor multiplicative independence is assumed.
There is no restriction on the sizes or denominators of the matrix
entries. The degree enters only in passing from the height bound
to a finite list. For independent $x$, the equations determine
$A$ uniquely, since two possible rows would differ by an element
of $L_x$.

The usual bounded height theorem for tori
\cite[Corollary~1.3]{hab} applies off the anomalous subvarieties.
For the product of the $n$ curves $x_i+y_i=1$, this leaves the
empty set as soon as $n\ge2$. The Nahm relations have a special feature. On a logarithmic
tangent vector $(u,v)$ at a positive point one has $u^*v<0$
unless the vector is zero. In the kernel of any of our normalized
relations one has $u^*v\ge0$. This sign argument survives passage
to a compact family of matrices and gives the injectivity used
in Section~\ref{height}.

\subsection{The isolation statement}
Allow a real parameter $a\in\R^n$ in the summand through the factor
$\exp(-a^t\nu)$. Denote the resulting sum, with $c=0$ and
$q=e^{-\eps}$, by $Z(a,\eps)$. We use $z$ for the moving point.
The logarithm of the sum has an expansion
\begin{equation}\label{expansion}
 \log Z(a,\eps)\sim \frac{F(a)}{\eps}+J_0(a,b)
            +\sum_{k\ge1} J_k(z,b)\eps^k,\qquad
 a=A\log z-\log(1-z).
\end{equation}
For rational $A,b$ the $J_k$ with $k\ge1$ are rational functions
of $z$. We also use logarithmic coefficients $\lambda_k$ in the
normalization that removes the factor $e^{-n\eps/24}$ from the sum.
Thus $\lambda_1=J_1+n/24$ and $\lambda_k=J_k$ for $k\ge2$.
At $a=0$ we have $z=x$. Modularity forces
\begin{equation}\label{necessary}
  J_1(x,b)=c,\qquad J_k(x,b)=0\quad(k\ge2).
\end{equation}
Define
\begin{gather*}
 X_i=\frac{z_i}{1-z_i},\quad H=A+\diag(X_i),\quad
 D=\det H,\quad G=H^{-1},\\
 \cU_A=\{z:D\ne0,\ z_i\notin\{0,1\}\text{ for }1\le i\le n\}.
\end{gather*}
For fixed $A,b$ let $V_j\subset\cU_A$ be the common zero set of
$J_2,\ldots,J_j$ in the moving point variables over $\C$, with
$V_1=\cU_A$. Write
\[
 R_j(c)=V_j\cap\{J_1=c\},\qquad
 V_\infty=\bigcap_{j\ge1}V_j,\qquad R_\infty(c)=\bigcap_{j\ge1} R_j(c).
\]
We call these sets radial fibres. The ordinary equations
\eqref{nahm} select the point at which we study a fibre. We do
not impose them on the moving variables.

If $x$ is isolated in $R_j(c)$, Corollary~\ref{degree} gives $j\ge n$ and
\[
 [\Q(x):\Q]\le 3^n n!\,\frac{j!}{(j-n)!}.
\]
The bound at $j=n$ is $3^n(n!)^2$. This estimate requires no
independence hypothesis. The problem is to prove isolation at
an order controlled by the rank alone.

\begin{theorem}\label{iso}
There is a computable order $j(n)\ge 2$ such that if $x\in V_{j(n)}$,
then
\[
        \dim_x V_{j(n)}
          \le \min\{\dim_\Q L_x,\lfloor n/2\rfloor\}.
\]
More precisely, every irreducible component $Y$ of $V_{j(n)}$ on
which $m$ coordinates are nonconstant satisfies $2\dim Y\le m$.
If $Y$ contains $x$ and equality holds, its moving coordinates
can be partitioned into pairs $z_i+z_l=1$.
In particular an independent positive point satisfying the higher
radial conditions is isolated in their common zero set.
\end{theorem}

A second stopping order $j_{\rm fix}(n)\le j(n)$ applies when
one keeps $J_1=c$. Proposition~\ref{jacobi} gives sharp thresholds
for the two tests on the identity matrix with zero shift.
Theorem~\ref{line} describes the rank-three germ more precisely.
The examples following it show a single line, three lines and an
isolated point, all with dependent coordinates.

\subsection{A criterion on a curve}
If the higher radial equations vanish along a curve, which part of
the Hessian $G=\nabla_a^2 F$ must be constant? The following
criterion uses only rational functions and differentials.

Let $C$ be a smooth projective geometrically integral curve over
a number field $K$. For a column $\omega$ of $n$ meromorphic
differentials write $W$ for the smallest constant subspace of $K^n$ containing its directions.
Thus $w$ annihilates $W$ exactly when $w^t\omega=0$.
At a prime $\mathfrak p$ with residue field $\F_p$ a bar denotes
reduction, and $(p)$ denotes entrywise $p$-th power. For reductions we fix a model of
the curve and the data away from finitely many primes.

\begin{curvecriterion}[Frobenius and two Wronskians]
Let $\omega,\alpha$ be columns of $n$ meromorphic differentials
on $C$ having at most simple poles. Suppose $\alpha=G\omega$ for
a symmetric matrix $G$ over $K(C)$. Assume that for infinitely many
primes $\mathfrak p$ of $K$ with residue field $\F_p$ there is a
column $T_{\mathfrak p}$ of rational functions on the reduced
curve satisfying
\[
 T_{\mathfrak p}^{\,t}\bar\omega=0,\qquad
 \dd T_{\mathfrak p}=\bar\alpha-\bar G^{(p)}\bar\omega .
\]
Then $G$ restricts to a constant bilinear form on $W\times W$.
In other words, $u^tGv$ belongs to $K$ for every $u,v\in W$.
\end{curvecriterion}

For Nahm sums with rational $A$ and $b$ take an algebraic curve
over $\Qb$ mapping generically into $\cU_A$. On its smooth
projective model set $\alpha=\dl z$ and
$\omega=A\dl z-\dl(1-z)$. Suppose $J_{p-2}$ is constant on the
curve for every sufficiently large rational prime $p$. The first
identity in Theorem~A follows by differentiating along the curve
and reducing the column $p\nabla_aJ_{p-2}$. Proposition~\ref{congruence}
supplies the second identity. If the curve passes through the
positive point, the residues of $\omega$ then give
$W\subset L_x\otimes_\Q\Qb$ after extending scalars (Theorem~\ref{constant} and
Lemma~\ref{tame}). A nonconstant curve therefore contradicts
independence.

At a single $\F_p$-point where the data are regular, the right
side of the differential identity vanishes because Frobenius fixes
the value of $G$ there. On the curve, the entries of $\bar G^{(p)}$
can vary even though their derivatives vanish. A first Wronskian
eliminates the unknown column $T_{\mathfrak p}$. A second one
separates the coefficients of the resulting identity. This leaves
a fixed system of linear equations over $K$. One prime gives only
a congruence for that system. Infinitely many primes give a
characteristic-zero identity that forces constancy.

The same criterion may be useful for other $q$-series with a
moving saddle. A natural place to look is the comparison of
Nahm expansions at roots of unity with the conjectural expansions
of Kashaev invariants in \cite{gz}. One would need differentials
with at most simple poles on a curve of critical points and an identity for
a varying gradient as above. Agreement of expansions at one saddle,
or the Frobenius compatibility of series in a Habiro ring
\cite{habiro}, does not by itself supply these data. We make no
application to knot invariants here.

\paragraph{From isolation to finiteness.}
The curve argument gives isolation at independent points of
$V_\infty$. Noetherianity gives a finite truncation of the full
system without specifying its order. Section~\ref{effective}
instead tests a geometric property of curves. The test can succeed
before the full system stabilizes, and we prove that it eventually
does succeed. Counting isolated conjugates then bounds the degree
of the positive point. Section~\ref{height} turns this degree bound
into a finite list of points. Section~\ref{shifts} excludes solutions
at infinity in the shift variables and completes the proof of
Theorem~\ref{fin}. The degree estimate counts isolated points and
gives no complexity bound for the algorithm.

\paragraph{What happens when isolation fails?}
Section~\ref{fam:section} gives integral rank-three matrices $A_k$
with Nahm fields $\Q(2^{1/k})$. For three families of shifts the
full radial fibre contains a curve, and its reduced germ in twist
coordinates is a line. When $k\ge3$ the first two conditions in
\eqref{necessary} already force the shift into one of these families.
All higher conditions then hold, yet an oscillating term beyond the
power series rules out modularity. We also determine all modular
shifts for $k=2$, including one outside the plane $B_2+B_3=0$.
Section~\ref{rankfour:section} gives an indecomposable modular
rank-four example whose Nahm field has degree sixteen.

\section{The moving positive point}\label{moving}
Write $Z_0$ for $Z$ with $b=0$. Since $Z(a,\eps)=Z_0(a+\eps b,\eps)$,
it is enough to start with $Z_0$. Put
\[
 \Phi(u)=-\tfrac12 u^tAu+
    \sum_i\left(\pi^2/6-\operatorname{Li}_2(e^{-u_i})\right),
 \qquad F(a)=\max_{u\ge0}\{\Phi(u)-a^tu\}.
\]
The objective tends to $-\infty$ at infinity, has infinite inward
derivative at a coordinate face and is strictly concave. Its maximizer
$u(a)$ is interior. With $z_i=e^{-u_i(a)}$ one has
\begin{equation}\label{Hessian}
 a=A\log z-\log(1-z),\quad
 \nabla F(a)=\log z,\quad \nabla^2 F(a)=G,\quad
 \dd a=H\dl z .
\end{equation}
These assertions follow by differentiation, including the sign in
$\nabla F=-u$. The inverse $z(a)$ is real analytic and has a holomorphic germ
near every real $a$. In particular the solution $x$ at zero
is unique. It is algebraic. Indeed, after clearing the rational
exponents the Laurent equations have invertible logarithmic
Jacobian at $x$ by \eqref{Hessian}. Hence $x$ is an isolated point
of a variety over $\Q$.

For $h\in\C^n$ denote differentiation in the $a$ variables by
$D_h=\sum_i h_i D_i$, where
\begin{equation}\label{deriv}
 D_i=\partial_{a_i}=\sum_j G_{ji} z_j\partial_{z_j}.
\end{equation}
The derivations commute. Their commutators vanish as rational identities
also for indeterminate symmetric $A$, by the real open set just
described.

\begin{lemma}\label{saddle}
Expansion \eqref{expansion} holds locally uniformly for real $a$.
One has
\[
 J_0(a,b)=b^t\log z-\tfrac12\log\big(D\prod_i(1-z_i)\big).
\]
For $k\ge1$ the $J_k$ are effectively obtainable in
\[
 \cR=\Q[A_{ij}\ (i\le j), b_i,z_i,z_i^{-1},(1-z_i)^{-1},D^{-1}].
\]
The degree in $b$ is at most $k+1$, with homogeneous part
of degree $k+1$ equal to $D_b^{k+1}F/(k+1)!$.
\end{lemma}
\begin{proof}
We give the uniformity argument for the saddle expansion of
Vlasenko and Zwegers \cite{vz} and Garoufalidis and Zagier
\cite{gz}. At $u=\eps\nu$ in a compact subset of the positive
orthant, use the infinite tail of each factorial and the eta
transformation. In one coordinate this gives
\[
 \log\frac1{(q)_\nu}\sim
 \frac{\pi^2}{6\eps}+\tfrac12\log\frac{\eps}{2\pi}
 -\frac{\eps}{24}
 -\sum_{j\ge0}\frac{B_j\eps^{j-1}}{j!}
                 \operatorname{Li}_{2-j}(e^{-u}),
 \qquad B_1=-1/2 .
\]
Indeed the logarithm of the tail is
$-\sum_{m\ge1}e^{-mu}/(m(e^{m\eps}-1))$.
Taylor expansion to any fixed order has uniform remainder after
summation, also with any fixed number of $u$ derivatives. This
follows by splitting at $m\eps=1$ and using exponential decay.

For the tails of the lattice sum use
$\log(1/(q)_\nu)\le\eps^{-1}\int_0^{\eps\nu}-\log(1-e^{-v})\,dv$
and the global quadratic upper bound on the phase with curvature
at least the smallest eigenvalue of $A$. After
$u=u(a)+\sqrt\eps\,w$, it suffices to take
$|w|\le|\log\eps|$ to every algebraic order, uniformly for $a$
in a small compact neighborhood. Taylor expansion there, taken
two or more orders beyond the desired precision to absorb powers
of $|\log\eps|$, gives Gaussian polynomials. Extending these to the
whole lattice and applying Poisson summation replaces the sum by
the integral with error smaller than any power. The Gaussian has
covariance $G$. Odd polynomials integrate to zero, and the Gaussian
normalization gives the stated constant term. All subsequent
derivatives of the phase of order at least three and the derivatives
of the logarithmic amplitude of positive order are rational in $z$.
The remaining polylogarithms have nonpositive index. Wick pairing
therefore gives the asserted ring and an algorithm at each order.
Finally expand at $a+\eps b$ to get the leading homogeneous term.
\end{proof}

For clarity, let $w$ be the width of the cusp zero for a group
on which $f_{A,b,c}$ is modular. At $\tau=i\eps/(2\pi)$ the local
parameter $\exp(-2\pi i/(w\tau))$ is $e^{-4\pi^2/(w\eps)}$.
The Laurent expansion at that cusp therefore gives
\[
 \log f_{A,b,c}\bigl(i\eps/(2\pi)\bigr)
 =-\frac{4\pi^2 m}{w\eps}+\log a_m
       +O\bigl(e^{-4\pi^2/(w\eps)}\bigr),
\]
where $m$ is the first exponent and $a_m>0$ by positivity of the
series on this ray. On the other hand, the same logarithm is
$\log Z(0,\eps)-c\eps$. Comparing positive powers of $\eps$
gives \eqref{necessary}, including the sign of $c$.

\section{A congruence for the gradient}\label{prime}
We derive the differential identity needed in Theorem~A before
restricting the variables to a curve. The issue is integrality.
At the order we use, the shift equations determine a gradient
whose denominators can contain $p$. After multiplication by $p$
one term from the leading phase survives reduction and determines
the whole column.

For a number field $K$ and a finite prime $\mathfrak p$ write
\[
 R=\mathcal O_{K,\mathfrak p}
 [z_i,z_i^{-1},(1-z_i)^{-1},D^{-1}].
\]
Bars denote reduction at $\mathfrak p$ and a superscript $(p)$
denotes entrywise $p$-th power.

\begin{proposition}\label{congruence}
Let $\mathfrak p$ have residue field $\F_p$ with $p\ge5$.
Suppose $A=A^t$ and $b$ have entries in $\mathcal O_{K,\mathfrak p}$.
The column $p\nabla_a J_{p-2}$ belongs to $R^n$.
Its reduction $T$ satisfies
\begin{equation}\label{frobenius}
        \dd T=\dl z-\overline G^{(p)}\dd a,
        \qquad \dd a=\overline H\dl z .
\end{equation}
In positive characteristic $\dd a$ denotes the displayed vector of
differentials. No logarithm needs to be defined there.
\end{proposition}

\begin{proof}
We first derive a system of linear equations for the successive
gradients. The matrix of the system will be $H$ at every order.
Its determinant remains nonzero after reduction, since in the
independent variables $X_i$ the coefficient of $\prod_i X_i$ in
$D$ is one. The entries of $G$ lie in $R$, so the derivations
\eqref{deriv} preserve $R$ and commute with reduction.

\smallskip\noindent\emph{The shift identity.}
For a constant real vector $h$ write the expansion of
$\log Z(a+\eps h,\eps)-\log Z(a,\eps)$ as $h^t\log z+S_h$.
The first term is $D_hF$ by \eqref{Hessian}. In the remaining
series $S_h=\sum_{m\ge1}s_{h,m}\eps^m$, Taylor expansion gives
\begin{equation}\label{ratio}
 s_{h,m}=\frac{D_h^{m+1}F}{(m+1)!}
   +\sum_{j=0}^{m-1}\frac{D_h^{m-j}J_j}{(m-j)!}.
\end{equation}
The extra derivative on $F$ accounts for the factor $1/\eps$
in \eqref{expansion}. All the derivatives in \eqref{ratio} are
rational functions of $z$. In particular
$D_h^{m+1}F=D_h^{m-1}(h^tGh)$, and $J_0$ occurs only through
derivatives of the logarithms in Lemma~\ref{saddle}.

Write $A_i=Ae_i$ for column $i$ of $A$ and $c_i=b_i+A_{ii}/2$.
The difference $Z(a,\eps)-Z(a+\eps e_i,\eps)$ inserts the factor
$1-q^{\nu_i}$ in the summand. This kills the terms with $\nu_i=0$
and cancels the last factor of $(q)_{\nu_i}$ in every other term.
On writing $\nu=\mu+e_i$, the quadratic and linear terms in the
exponent of $q$ change by $A_i^t\mu+c_i$. Consequently, suppressing
the common argument $\eps$, we have the exact identity
\[
 Z(a)-Z(a+\eps e_i)=e^{-a_i-\eps c_i}Z(a+\eps A_i).
\]
Divide by $Z(a)$ and use $e^{-a_i}z^{A_i}=1-z_i$ from
\eqref{Hessian}. The expansion of the resulting identity is
\begin{equation}\label{contig}
 1-z_i\exp S_{e_i}
 =(1-z_i)\exp\big(S_{A_i}-\eps(b_i+A_{ii}/2)\big).
\end{equation}
We obtained this for positive definite real $A$ and $0<z_i<1$.
At each order both sides are rational in $A,b,z$, so equality
on this open set proves the identity for the algebraic parameters
of the proposition.

\smallskip\noindent\emph{The integral orders.}
Put $y_m=\nabla_a J_{m-1}$. At order one we have
$s_{h,1}=h^ty_1+h^tGh/2$. The coefficient of $\eps$ in
\eqref{contig} therefore gives
\[
 -z_i\big((y_1)_i+G_{ii}/2\big)
  =(1-z_i)\big(A_i^ty_1+A_i^tGA_i/2-c_i\big).
\]
After division by $1-z_i$, the two terms involving $y_1$
combine to give
\[
        (Hy_1)_i=c_i-\tfrac12\big(X_iG_{ii}+A_i^tGA_i\big).
\]
The right side belongs to $R$, and multiplication by $G$ proves
$y_1\in R^n$. This calculation avoids any integrality assertion
about $J_0$ itself.

At order $m$ the last term in the sum in \eqref{ratio} is
$h^ty_m$. It enters the exponential linearly, since any product
of two or more positive-order terms of total order $m$ uses only
orders below $m$. Write
\[
 \begin{aligned}
 [\eps^m]\exp S_{e_i}&=(y_m)_i+L_{i,m},\\
 [\eps^m]\exp(S_{A_i}-\eps c_i)&=A_i^ty_m+R_{i,m}.
 \end{aligned}
\]
The same rearrangement as at order one gives
$(Hy_m)_i=-X_iL_{i,m}-R_{i,m}$. Suppose that $y_1,\ldots,y_{m-1}$
have entries in $R$. For either shift $h$ the earlier terms
$D_h^{m-j}J_j$ with $j<m-1$ are obtained by applying
$D_h^{m-j-1}$ to $h^ty_{j+1}$. Thus their numerators belong to $R$.
The factorials from \eqref{ratio} have arguments at most $m+1$,
and those from the exponential have arguments at most $m$.
For $m\le p-2$ they are all units. Both remainders belong to $R$,
which proves $y_m\in R^n$ by induction.

\smallskip\noindent\emph{The first exceptional order.}
At $m=p-1$ the only possible denominator divisible by $p$ in
either remainder comes from $D_h^pF/p!$. Multiplying the system
by $p$ and applying $G$ gives $p y_{p-1}\in R^n$. We may now
reduce the scaled coefficients. Wilson's congruence gives
$1/(p-1)!\equiv-1\pmod p$, so
\[
 \overline{p s_{h,p-1}}=\bar h^t T-\overline{D_h^p F}.
\]
Let $d_i=\overline{D_i^p F}$, where the expression reduced is the
rational function $D_i^{p-2}G_{ii}$. The derivations commute, so
in expanding $D_h^pF$ each mixed derivative has a multinomial
coefficient divisible by $p$. The derivative itself is integral,
being obtained from an entry of $G$ by $p-2$ differentiations.
The pure terms have coefficients $\bar h_i^p=\bar h_i$ for
$h$ integral at $\mathfrak p$. Thus $\overline{D_h^p F}=\bar h^t d$.

Every product of lower-order coefficients in the exponential
vanishes after multiplication by $p$ and reduction. The $i$th
row of \eqref{contig} at this order therefore reads
\[
       \bar X_i(T_i-d_i)+\bar A_i^t(T-d)=0 .
\]
These are the rows of $\bar H(T-d)=0$. Inverting $\bar H$ gives
\begin{equation}\label{Ti}
                T_i=\overline{D_i^p F}.
\end{equation}

\smallskip\noindent\emph{Differentiating the reduced column.}
We need the identity $D_i^p=D_i$ on the rational function field
$\F_p(z)$. Here and below we use $D_i$ also for the reduced
derivation. Its $p$-fold iterate is a derivation, since all the
intermediate binomial coefficients in the iterated product rule
vanish. Lift the entries $\bar A_{jk}$ to integers $a_{jk}$ and put
$Y_j=\bigl(\prod_k z_k^{a_{jk}}\bigr)/(1-z_j)$. Then
\[
           \dl Y=\bar H\dl z,\qquad D_iY_j=\delta_{ij}Y_j .
\]
It follows that $D_i^p-D_i$ kills each $Y_j$. Their logarithmic
differentials form a basis, so the derivation is zero.

For any derivation $D_*$ in characteristic $p$ and nonzero $f$,
put $u=D_*f/f$. We use the identity
\[
                    D_*^{p-1}u=D_*^pf/f-u^p .
\]
Indeed $D_*^mf/f$ is the sum over partitions of $m$ labels of the
products $\prod_B D_*^{|B|-1}u$ over their blocks $B$.
To pass from $m$ to $m+1$, differentiation adds the new label
to an existing block and multiplication by $u$ adds a singleton.
For $m=p$ a cyclic permutation of the labels preserves the product.
Each orbit has length $p$ except for the partitions into singletons
and into one block. In fact an invariant partition has blocks of
equal size dividing $p$. Only $u^p$ and $D_*^{p-1}u$ survive.

In \eqref{Ti} we first commute $D_j$ past $D_i$ in characteristic
zero until the mixed derivative $D_iD_jF=G_{ij}$ appears.
This permits the use of the preceding identities entirely on
rational functions. With $f=z_j$ we get
\[
 D_jT_i=\overline{D_i^{p-1}G_{ij}}
       =D_i^{p-1}(D_i z_j/z_j)
       =\bar G_{ij}-\bar G_{ij}^{\,p}.
\]
The middle equality uses the symmetry of $G$. The $D_j$ are dual
to the entries of $\dd a$, so $\dd T=(\bar G-\bar G^{(p)})\dd a$.
Since $\bar G\,\dd a=\dl z$, this is \eqref{frobenius}.
\end{proof}

\section{Curves in a radial fibre}\label{curve}
Work over $\Qb$. Let $C$ be a smooth projective irreducible curve,
with a nonconstant rational map $z$ into $\cU_A$. On $C$ put
\begin{equation}\label{forms}
 \alpha=\dl z,\qquad \beta=\dl(1-z),\qquad
 \omega=A\alpha-\beta=H\alpha .
\end{equation}
These are vectors of meromorphic differentials. Locally the
entries of $\omega$ are the differentials of the twist coordinates
$a_i$. Formula \eqref{forms} makes sense on the whole curve,
independently of the choice of logarithms.

Let $W$ be the smallest constant subspace of $\Qb^n$ containing
the directions of $\omega$. Concretely, divide $\omega$ by a
nonzero rational differential and span the values of the resulting
vector on any dense open set where it is regular. Changing the
differential just rescales the vector at a general point.
Equivalently $w$ annihilates $W$ if and only if $w^t\omega=0$
as a rational differential. We will need a second description.
The space $W$ is spanned by the residue vectors
\begin{equation}\label{ord}
 u_P=A m_P-n_P,\qquad
 m_P=\ord_P z,\quad n_P=\ord_P(1-z)\qquad(P\in C).
\end{equation}

To see this, consider a constant linear combination of the $2n$
entries of $\alpha,\beta$. Its residues are obtained by applying
the integer matrix with rows $(m_P^t,n_P^t)$ to the coefficient
column. Only finitely many rows are nonzero. The kernel over
$\Qb$, or even over $\C$, is spanned by integral vectors, since
one can solve the equations over $\Q$ and clear denominators.
For an integral vector $(r,s)$ in the kernel the rational function
$z^r(1-z)^s$ has zero divisor, hence is constant on $C$. Its
logarithmic differential is therefore zero. By linearity every
combination with zero residues vanishes. Applied to $w^t\omega$,
this says that the annihilator of the $u_P$ is exactly the
annihilator of $W$, as claimed. In particular $W$ is defined over
$\Q$ for rational $A$. Also $W\ne0$, since $H$ is generically
invertible and at least one coordinate of $z$ varies.

We first specialize Theorem~A to the radial coefficients.
The simplest case is $W=\Qb h$ for a single direction $h$.
Writing $\omega=h\eta$ with $\eta$ a nonzero differential, we
have $h^t\alpha=(h^tG(z)h)\eta$. In this case the theorem says
that the quotient $h^t\alpha/\eta$ is constant. In higher dimension
one has to recover all the pairings on $W$ from the same vector
of differentials.

\begin{theorem}\label{constant}
Suppose $A=A^t,b$ are algebraic, and $J_{p-2}(z,b)$ is constant on
$C$ for all sufficiently large rational primes $p$. Then
\begin{equation}\label{const}
 w^t\alpha=w^t G(z(Q))\omega
 \qquad (w\in W)
\end{equation}
for every $Q$ at which $z(Q)\in\cU_A$. Equivalently the restriction
of the symmetric form $G(z)$ to $W\times W$ is constant along $C$.
\end{theorem}

\begin{proof}[Deduction from Theorem~A]
Choose a number field defining the curve, the functions $z_i$ and
the parameters. The residue description of $W$ shows that the
space of constant relations is preserved under extension of scalars.
On the open set where $z$ takes values in $\cU_A$,
the forms \eqref{forms} satisfy $\alpha=G\omega$. They have at most simple poles on $C$,
since every logarithmic derivative does. After shrinking the open set we may work on an affine model
on which all $z_i$, $1-z_i$ and $D$ are units away from finitely
many primes.

There are infinitely many primes of this field with residue field
$\F_p$ for some rational prime $p$. To recall the elementary
argument, let $P$ be the minimal polynomial of an integral primitive
element. If only finitely many primes divided its nonzero values on
the integers, let $N$ be their product and choose $a$ with $P(a)\ne0$.
The integral polynomial $P(a+NP(a)T)/P(a)$ is congruent to one
modulo every such prime. A value of absolute value greater than one
gives a contradiction. Away from the primes dividing the index
of the order generated by the primitive element, a root of $P$
modulo $p$ gives a prime of residue degree one.

For each large $p$ in the hypothesis, constancy on
$C$ gives
\[
  0=p\,\dd_C J_{p-2}(z,b)
    =\big(p\nabla_a J_{p-2}\big)^t\omega .
\]
At every good prime with residue field $\F_p$ the column on the
right is integral on the chosen open set by
Proposition~\ref{congruence}. Reducing this pairing therefore gives
the first identity of Theorem~A even if the constant value of
$J_{p-2}$ has a denominator divisible by $p$. Equation~\eqref{frobenius}
supplies the other identity of Theorem~A. The constancy of the
restricted form gives \eqref{const} because $\omega$ takes its
directions in $W$.
\end{proof}

\subsection{Eliminating the Frobenius powers}
\begin{proof}[Proof of Theorem~A]
We use two facts about differentiation. In characteristic $p$,
an entry of $\bar G^{(p)}$ behaves under differentiation like a
constant. In characteristic zero, a rational function on a smooth
projective curve whose differential has at most simple poles is
constant. The two Wronskians below let us pass from the first fact
to the second.

We may assume $W\ne0$.
Choose a constant matrix $E$ with $k=\dim W$ columns forming a
basis of $W$. With a separating rational function $t$ on $C$ write
\[
  \omega=E f\,\dd t,\qquad
  g=E^t\alpha/\dd t,\qquad B=E^t G E .
\]
Then $g=Bf$. We will show that $B$ is the unique solution of a
linear system over $K$. The $k$ entries of $f$ are independent
over the constant field, since a relation would put the values
of $\omega/\dd t$ in a proper subspace of $W$. Thus the Wronskian
matrix
\[
 M=\big(f_i^{(j)}\big)_{0\le j<k,\,1\le i\le k},
 \qquad {}' = \dd/\dd t ,
\]
is invertible over the function field. Indeed, dividing all the
functions by $f_1$ divides the Wronskian determinant by $f_1^k$
by the product rule. Expansion along the first column now gives
the Wronskian of $(f_i/f_1)'$ for $i>1$. A constant relation
among these derivatives would make the corresponding combination
of the ratios constant in characteristic zero. This would give
a relation among the original functions, proving the claim by
induction on $k$.

\smallskip\noindent\emph{Eliminating the unknown column.}
Introduce a $k\times k$ matrix $\Lambda$ of independent variables
with $\Lambda'=0$ and put $v_\Lambda=g-\Lambda f$. Define a column
$R_\Lambda$ by the equations
\begin{equation}\label{solve}
 (f^{(j)})^t R_\Lambda =
 -\sum_{i=1}^j \binom ji (f^{(j-i)})^t v_\Lambda^{(i-1)}
 \qquad(0\le j<k).
\end{equation}
For $j=0$ the right side is zero. These are the equations one
gets by differentiating $f^tU=0$ and replacing $U',U'',\ldots$
by $v_\Lambda,v_\Lambda',\ldots$. Since the coefficient matrix
is $M$, they determine $R_\Lambda$ uniquely. Both $R_\Lambda$ and
the column
\[
                    Z_\Lambda=R_\Lambda'-v_\Lambda
\]
are affine linear in $\Lambda$ over $K(C)$. The second column
measures whether the solution of \eqref{solve} actually has the
prescribed derivative.

Reduce at a prime in the hypothesis and put $U=\bar E^tT_{\mathfrak p}$.
We suppress bars on the other data for a moment. The entries of $E$
reduce to elements of $\F_p$, so the two identities become
\begin{equation}\label{ODE}
       f^t U=0,\qquad U'=g-B^{(p)} f .
\end{equation}
All the fixed rational functions and the derivatives used here
reduce outside a finite set of primes. Indeed, restrict to a smooth
affine open on which $t$ is \'etale and the functions and
$(\det M)^{-1}$ are regular. These data spread out after inverting
finitely many primes, with differentiation in $t$ commuting with
reduction. We may do the same for any further finite list of fixed
functions. In particular a fixed nonzero rational function remains
nonzero at almost all primes, by including its inverse in the list.

Because $(B^{(p)})'=0$, successive differentiations of the first
identity in \eqref{ODE} give exactly \eqref{solve} with
$\Lambda=B^{(p)}$. Inverting $M$ gives $U=R_{B^{(p)}}$ in the
reduced function field. Substitution of $B^{(p)}$ for $\Lambda$
commutes with differentiation, so the second identity gives
\begin{equation}\label{eq:residual}
                   \bar Z_{\bar B^{(p)}}=0 .
\end{equation}
Here we have restored the bars to emphasize that we reduce the
fixed affine expression first and then substitute.

\smallskip\noindent\emph{Separating the coefficients.}
Choose a $K$-basis $h_1,\ldots,h_s$ of the space spanned by the
coefficient functions of all entries of $Z_\Lambda$, including
their constant terms. Thus
\[
          Z_\Lambda=\sum_{\ell=1}^s h_\ell c_\ell(\Lambda)
\]
with affine linear columns $c_\ell$ over $K$. We claim that
$c_\ell(B)=0$ for each $\ell$. If $s=0$ there is nothing to prove
for this claim. Otherwise the Wronskian of the $h_\ell$ is nonzero
by the same argument as for $M$. Excluding
finitely many further primes makes its reduction invertible.
Each column $\bar c_\ell(\bar B^{(p)})$ has derivative zero.
Differentiating \eqref{eq:residual} through order $s-1$ therefore
gives, entry by entry, a homogeneous system with this second
Wronskian as coefficient matrix. Hence
\[
       0=\bar c_\ell(\bar B^{(p)})
          =\bigl(\bar c_\ell(\bar B)\bigr)^{(p)}
       \qquad (1\le\ell\le s),
\]
where the last equality uses the residue field $\F_p$.
Frobenius is injective, so the fixed column $c_\ell(B)$ vanishes
modulo infinitely many primes. It vanishes in $K(C)$.

\smallskip\noindent\emph{Solving over the constant field.}
The affine system $c_\ell(\Lambda)=0$ has coefficients in $K$
and a solution $B$ over $K(C)$. Row reduction gives a solution
$\Lambda_0$ over $K$. For any such constant solution,
$Z_{\Lambda_0}=0$. If $L$ is a constant left inverse of $E$,
then $f\,\dd t=L\omega$, whence
\[
       \dd R_{\Lambda_0}=E^t\alpha-\Lambda_0 L\omega .
\]
The right side has at most simple poles. In characteristic zero a
pole of order $m>0$ of a rational function gives a pole of order
$m+1$ of its differential. Thus each entry of $R_{\Lambda_0}$
is regular on the projective curve and hence constant. It follows
that $g=\Lambda_0 f$. Independence of the entries of $f$ over
$K$ determines every row of $\Lambda_0$ uniquely. A linear system
over $K$ with a unique solution retains that solution over $K(C)$.
Consequently $B=\Lambda_0$, which is the required constancy on
$W\times W$.
\end{proof}

\subsection{A relation at the positive point}
Theorem~\ref{constant} concerns a curve with algebraic parameters
and uses no distinguished point on it. When the curve passes
through $x$, we can evaluate a certain constant rational function
twice, first at a zero or pole of its factors and then at $x$.
The former evaluation determines it up to sign. The latter
uses positivity and the ordinary Nahm equations.

\begin{lemma}\label{tame}
Suppose $A$ is rational symmetric, the curve satisfies \eqref{const},
and $z(O)=x$ at a point $O$ of its normalization, where $x$ satisfies
\eqref{nahm}. Then $W\subset L_x\otimes_\Q\Qb$.
\end{lemma}
\begin{proof}
Fix a place $P$ and abbreviate $m=m_P$, $n'=n_P$, $u=A m-n'$.
Choose $Q$ independently with $z(Q)\in\cU_A$ and put $G_Q=G(z(Q))$.
Taking residues at $P$ in \eqref{const} gives
$w^t(m-G_Q u)=0$ for all $w\in W$. This uses only the value of
$G$ at $Q$, even if $z$ has a pole at $P$. Since $\omega$ has
directions in $W$, we get $(m-G_Q u)^t\omega=0$. Also $u\in W$
by \eqref{ord}, so another application of \eqref{const} gives
\[
              u^t\alpha=u^tG_Q\omega=m^t\omega .
\]
Substitute $u=Am-n'$ and $\omega=A\alpha-\beta$. The terms
involving $A$ cancel by symmetry, leaving
$m^t\beta-(n')^t\alpha=0$. This is the logarithmic differential of
\[
                   \prod_i(1-z_i)^{m_i}z_i^{-n'_i}.
\]
The product is therefore constant. To evaluate it at $P$, if
$z_i$ tends to zero then $n'_i=0$ and the factor tends to one.
If $z_i$ tends to one then $m_i=0$ and again the factor tends
to one. At a pole we have $m_i=n'_i$, and the factor is
$((1-z_i)/z_i)^{m_i}$ with limit $(-1)^{m_i}$. All other
coordinates have both orders zero. The constant is thus a sign.
At $O$ all the factors are positive, so the sign is $+1$.
Taking real logarithms and applying \eqref{nahm} yields
\[
   0=m^t\log(1-x)-(n')^t\log x=u^t\log x .
\]
The rational vectors $u$ obtained as $P$ varies span $W$ by
\eqref{ord}. Each belongs to $L_x$, as required.
\end{proof}

On $\cU_A$ the ideal of all the higher equations is finitely
generated by Noetherianity. If $x$ is nonisolated in $V_\infty$,
we may therefore choose a positive-dimensional component through
$x$ and take successive general linear sections through $x$, all
over $\Qb$, to obtain an irreducible curve in the fibre. On its
normalization choose a point above
$x$. Every $J_{p-2}$ with $p\ge5$ vanishes on this curve, so
Theorem~\ref{constant} and Lemma~\ref{tame} give a nonzero
rational relation among the $\log x_i$. This proves isolation
for independent points in the full fibre.

\section{A computable order for isolation}\label{effective}
We have just used infinitely many coefficients to prove isolation
at an independent point. There are two separate questions about
how many coefficients suffice. Does a single order work for every
choice of the data in rank $n$? If so, how can we recognize an
order that works?

For the first question, clear denominators in the universal $J_k$
on $\cU_A$ and let $I_j$ be the ideal generated by the numerators
of $J_2,\ldots,J_j$ in the polynomial ring in $A,b,z$. We keep
$A$ and $b$ as variables here. The increasing sequence $I_j$
stabilizes by Noetherianity, say at $j_0(n)\ge n$. Each later numerator
is then a polynomial combination of the first ones. Specializing
such a relation shows that $V_{j_0(n)}=V_\infty$ for every choice
of the parameters. This gives a uniform, though ineffective,
degree bound for independent points by B\'ezout. Together with the
height and shift arguments below it suffices for the qualitative
part of Theorem~\ref{fin}.

The difficulty with using the ideals to compute a bound is that
$I_j=I_{j+1}$ only accounts for one more numerator. It tells us
nothing about $I_{j+2}$. Instead we ask when the conclusion
\eqref{const} of Theorem~\ref{constant} holds on enough curves in
$V_j$. The last proof in Section~\ref{curve} indicates why this
can suffice. A positive-dimensional component through $x$ would
supply a curve, and \eqref{const} on that curve would supply a
multiplicative relation among the $x_i$.

To make this a finite test we first bound the degrees of the
coefficient equations. This gives a bound on the degrees of the
curves we will need. A plane presentation then lets us describe
all these curves using a bounded number of coefficients. The
bound for isolated points is a separate count, in which we
keep track of the degree of each equation.

\subsection{Clearing the determinant}
Put $S=\prod_i(1-z_i)$ and
\[
 M=\diag(1-z_i)H=\diag(1-z_i)A+\diag(z_i),\qquad P=\det M=SD.
\]
We will use the following multidegree estimate for every $k\ge1$.
\begin{equation}\label{polydegree}
 N_k=P^{3k}J_k\in\Q[A_{il}\ (i\le l),b,z],
 \qquad \deg_{z_i}N_k\le3k\quad(1\le i\le n).
\end{equation}
It is useful to separate regularity at $z_i=1$ from the number of
Gaussian pairings.

\paragraph{Regularity.}
Work in characteristic zero over the polynomial ring in $A,b,z$
with $P$ inverted, denoted by $R_0$. The identity
$G=M^{-1}\diag(1-z_i)$ shows that $G$ has entries in $R_0$.
Each $D_i$ preserves this ring. There is a small difference
between the calculation we need here and the induction in
Proposition~\ref{congruence}. In that proof we inverted $1-z_i$
in the definition of $R$, so we could divide row $i$ by $1-z_i$.
Here we must exclude a pole at $z_i=1$, and this division is
unavailable in $R_0$.

Use the same remainders $L_{i,m},R_{i,m}$ as in that proof.
Before division, the coefficient of order $m$ in \eqref{contig}
gives
\[
 z_i(y_m)_i+(1-z_i)A_i^ty_m
          =-z_i L_{i,m}-(1-z_i)R_{i,m},
 \qquad y_m=\nabla_a J_{m-1}.
\]
The matrix on the left is $M$. At $m=1$ the remainders involve
only $G,A,b$ and rational constants. At each later order the new
terms on the right come from differentiating entries of $G$ and
earlier gradients, and from products of coefficients already
obtained. All factorials are units in $R_0$. Inverting $M$ thus
proves $y_m\in R_0^n$ by induction at every order.

For $k\ge1$ the chain rule now gives
\[
             z_i\partial_{z_i}J_k=(H\nabla_a J_k)_i .
\]
The right side has at most a simple pole along $z_i=1$, since
$P(1,\ldots,1)=1$ and hence no $1-z_i$ divides $P$. If $J_k$ had a pole of
order $h\ge1$, its leading Laurent term in $1-z_i$ would be
$u(1-z_i)^{-h}$ with $u\ne0$ independent of $z_i$. The leading
term after applying $z_i\partial_{z_i}$ would have coefficient
$hu$ and order $-h-1$. This contradicts the simple-pole bound.
It follows that $J_k$ is regular at the generic point of each
divisor $z_i=1$.

\paragraph{The determinant exponent.}
In Lemma~\ref{saddle} keep the shift as the linear term
$-\sqrt{\eps}\,b^tw$. A term of positive order $\eps^{l/2}$
from the factorial expansion has the form
\[
       -\frac{B_m(-w_i)^r}{m!\,r!}
                   \operatorname{Li}_{2-m-r}(z_i),
              \qquad r+2m=l+2,\quad r,m\ge0 .
\]
Here $m+r\ge2$. Such polylogarithms have only powers of $1-z_i$
as denominators and are bounded at infinity, as follows by applying
$z_i\partial_{z_i}$ repeatedly to $z_i/(1-z_i)$.
The linear shift and the constant eta correction have no such
denominators.

For clarity, a term with $r$ copies of $w_i$ and index $l$ costs
$\eps^{l/2}$ in the expansion. It has $r\le l+2\le3l$ since
$l\ge1$. The linear shift also satisfies this inequality.
On expanding the exponential to order $\eps^k$, the indices
add up to $2k$, giving at most $6k$ Gaussian factors. Pairing them
uses at most $3k$ covariance entries. Taking the formal logarithm
can multiply expectations of several different orders, but the
orders in any such product still add up to $k$. The same count
of covariance entries therefore applies to $J_k$.

Each row of $M$ is affine in its own variable. Thus $P$ and
every entry of $PG=\operatorname{adj}(M)\diag(1-z_i)$ are
multiaffine. In column $i$ the cofactor has omitted row $i$ of
$M$, so multiplication by $1-z_i$ preserves this property.
In a term with $h$ covariance entries, multiplication by $P^{3k}$
replaces these entries by entries of $PG$ and leaves $3k-h$
further factors of $P$. The only possible denominators now are
powers of the $1-z_i$. We have just proved regularity along each
of those divisors. Hence after addition all these factors cancel
in the polynomial ring. To bound the degree in $z_i$, let $z_i$
tend to infinity, keeping the other variables indeterminate.
The polylogarithm factors remain bounded and each of the $3k$
multiaffine factors grows at most linearly. This proves
\eqref{polydegree}.

Equivalently $D^{3k}J_k$ is polynomial of degree at most $3k$
in each $X_i$. Indeed it is $N_k$ evaluated at
$z_i=X_i/(1+X_i)$ and multiplied by $\prod_i(1+X_i)^{3k}$.
For rank two compare the finer information on Newton polygons
and their edges at orders two through five in
\cite[Propositions 2.1 and 2.3]{hb}.

\paragraph{Low orders.}
For comparison, the following are the coordinate degrees from exact
polynomial expansion with generic symmetric $A$ and generic $b$.
The proof above is independent of the table.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$n$ & $k$ & $P^{3k}J_k$ & $S^kP^{3k}J_k$\\
\midrule
1 & 1 & 3 & 4\\
1 & 2 & 5 & 7\\
2 & 1 & $(3,3)$ & $(4,4)$\\
2 & 2 & $(6,6)$ & $(8,8)$\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the table write $V_l$ for the coefficient of
$\eps^{l/2}$ in the exponent just described, including the shift
at $l=1$ and $-n/24$ at $l=2$. Set $W_0=1$ and
$W_l=l^{-1}\sum_{s=1}^l sV_sW_{l-s}$. With Gaussian expectation
of covariance $G$ one obtains $J_1=\mathbb E W_2$ and
$J_2=\mathbb E W_4-(\mathbb E W_2)^2/2$.

\subsection{Degree bounds for sections and isolated points}
Embed $(\mathbb P^1)^n$ by the Segre map. Its degree is $n!$,
as seen from its Hilbert polynomial $(d+1)^n$. A polynomial of
coordinate degrees at most $3k$ homogenizes to multidegree
$(3k,\ldots,3k)$. By factoring monomials it is the restriction
of a form of degree $3k$ in the Segre coordinates. This applies
to $N_k$ and also to $P^3(J_1-c)$.

Fix $j\ge1$ and put $d=3j$. Some coefficient equations may
vanish identically on components left by earlier equations.
To accommodate this, give an irreducible component $Y$ the weight
$\deg_{\rm Segre}(Y)\,d^{\dim Y}$, using the degree of its projective
closure. A component on which the next equation vanishes keeps
its weight. For a proper cut of a component of dimension $r$ by
a form of degree $e\le d$, B\'ezout gives
\[
 \sum_{Z\text{ in the cut}}\deg_{\rm Segre}(Z)\,d^{r-1}
       \le e\,\deg_{\rm Segre}(Y)\,d^{r-1}
       \le \deg_{\rm Segre}(Y)\,d^r .
\]
Discarding repetitions and components disjoint from the open set
can only decrease the sum. It starts at $n!d^n$, so every
positive-dimensional component has Segre degree at most $n!d^{n-1}$.

The affine degree is no larger. Indeed the Segre coordinates on
our chart include $1,z_1,\ldots,z_n$. Each affine linear section
used to count the affine degree is thus a hyperplane section
in Segre coordinates. Taking successive general affine sections
and retaining the components meeting the chart gives the claimed
inequality by B\'ezout. Our bound on the affine degree of a
positive-dimensional component is therefore
\begin{equation}\label{cutoff}
                         \mathcal B_j=n!(3j)^{n-1}.
\end{equation}
This bound, uniform under specialization, suffices for all the
curve sections below.

For isolated points we can retain the individual degrees. Write
$(j)_n^{\rm fall}=j(j-1)\cdots(j-n+1)$, taken to be zero when $j<n$.
For either $V_j$ or $V_j\cap\{J_1=c\}$ the number of distinct
isolated points is at most
\begin{equation}\label{segre}
                 E_j=n!\,3^n(j)_n^{\rm fall}\le n!(3j)^n .
\end{equation}
If there are fewer than $n$ equations, each nonempty germ
has positive dimension. Otherwise let $S_0$ be the finite set of
isolated points of the original system. We may assume
$S_0\ne\varnothing$. We will make $n$ successive
cuts, all through $S_0$. At each step retain only the components
containing at least one point of $S_0$. The choice of cuts is
for the degree estimate only, so this argument does not require
knowing $S_0$ in advance.

At step $r$ use equations of index at most $j-n+r$. Bring their
degrees up to $\delta_r=3(j-n+r)$ by multiplying by powers of the
Segre coordinate that equals one on the affine chart. We claim
that a general linear combination of these forms cuts every
retained component properly. Indeed, after $r-1$ proper cuts such
a component has dimension $n-r+1$. Choose a point of $S_0$ on it.
If all the available equations vanished on this component, only
$n-r$ equations of the original system would remain to cut the
component at this point. Each can lower the local dimension by
at most one, leaving dimension at least one. This contradicts
isolation in the original system.

For each retained component the combinations vanishing identically
on it thus form a proper linear subspace of the coefficient space.
We can avoid their finite union. If $D_r$ is the sum of the degrees
retained after step $r$, we get $D_0=n!$ and
$D_r\le\delta_r D_{r-1}$. After $n$ steps the retained components
are points, and all the points of $S_0$ remain. Hence
\[
          |S_0|\le D_n\le n!\prod_{r=1}^n3(j-n+r)=E_j .
\]
This proves \eqref{segre} even when other components of the
original system have positive dimension.

\subsection{A bounded plane representation}
We now return to the curves used for the stopping test. It is
easy to bound the degree of a general plane projection. We also
need to express each original coordinate on the projected curve
with a bound on both numerator and denominator. Otherwise we would
still have to test rational functions of unbounded degree.

\begin{lemma}\label{plane}
Let $Y\subset\mathbb A^n$ be an irreducible curve of degree $e$
over $\Qb$. Its function field admits generators $t,s$ with an
irreducible equation $P(t,s)=0$ of total degree at most $e$,
with $P_s\ne0$. Each coordinate $z_i$ is a quotient of polynomials
in $t,s$ of total degree at most $e$.
\end{lemma}
\begin{proof}
Here $P(t,s)$ denotes a plane equation, unrelated to the determinant.
On the smooth projective normalization $C$ of the projective
closure of $Y$, let $H_\infty$ be the pullback of the hyperplane at
infinity. Its degree is $e$ by the degree formula for a birational
map of curves. All affine coordinates have poles bounded by
$H_\infty$. Take an affine linear function $t$ whose linear part
does not vanish at any of the finitely many points at infinity.
The numerator then has no zero over infinity, so the pole divisor
of $t$ is exactly $H_\infty$. In particular
$[\Qb(C):\Qb(t)]=e$ by the degree formula applied to $t$.
For these facts see \cite[Sections 33.44 and 53.3]{stacks}.

There are $e$ embeddings over $\Qb(t)$ into a normal closure.
Every two of them differ on some $z_i$. Equality of their values
on $s=\sum c_i z_i$ therefore excludes a proper linear subspace of
the coefficient vectors $(c_i)$ over $\Qb$. Avoiding the finitely
many excluded subspaces makes $s$ a primitive element. The plane
image has degree at most $e$, since a general line pulls back to
the zeros of a function with poles bounded by $H_\infty$.
Its irreducible equation has degree $e$ in $s$ by primitivity and
hence total degree exactly $e$. Separability gives $P_s\ne0$.

Let $V$ be the space of polynomials of degree at most $e$ in $t,s$
on $C$. Its dimension is $\binom{e+2}{2}-1$ since the kernel in
this degree consists of scalar multiples of $P$. Both $V$ and
$z_i V$ are contained in $H^0(C,\mathcal O_C((e+1)H_\infty))$,
of dimension at most $1+e(e+1)$. Indeed the principal parts of a
function in this space have at most $e(e+1)$ coefficients and
determine the function up to a constant. This is also the linear
series bound of \cite[Lemma 53.3.5]{stacks}.
If $z_i$ is nonzero, then $\dim z_iV=\dim V$ and
\[
              2\dim V=e(e+3)>1+e(e+1).
\]
Consequently $V\cap z_iV$ contains a nonzero element $f=z_i g$,
$f,g\in V$, giving the required quotient $f/g$. A coordinate
identically zero has the representation $0/1$.
\end{proof}

\subsection{The stopping test}
\begin{proof}[Proof of Theorem~\ref{iso}]
For $j=2,3,\ldots$ form $N_2,\ldots,N_j$ by Lemma~\ref{saddle}
and \eqref{polydegree}. Use the bound $\mathcal B_j$ in \eqref{cutoff}.
We describe the test and prove that it eventually succeeds. We
then prove the dimension bounds at the first successful order.

\smallskip\noindent\emph{Testing an identity on a curve.}
We want to express \eqref{const} without first computing the
subspace $W$ of each possible curve. On a plane model, denote by
$\omega(P_i)$ and $\alpha(P_i)$ the values of $\omega/\dd t$
and $\alpha/\dd t$ at a point $P_i$ where they are defined.
As $P_1$ varies, the vectors $\omega(P_1)$ span $W$. Hence we may
replace $w$ in \eqref{const} by $\omega(P_1)$, evaluate the
differentials at $P_2$ and take $Q=P_3$. This gives the identity
\begin{equation}\label{test}
 \omega(P_1)^t\big(\alpha(P_2)-G(z(P_3))\omega(P_2)\big)=0
\end{equation}
on three independent copies of the curve. Independence of the
last two points is essential. With $P_3=P_2$ the expression
vanishes for every curve by \eqref{forms}. With $P_3$ free,
subtracting the identities for $P_3$ and $P_3'$ gives
\[
 \omega(P_1)^t\big(G(z(P_3))-G(z(P_3'))\big)\omega(P_2)=0 .
\]
The two outer vectors range independently over spanning sets of
$W$, so this is precisely constancy of the restricted form.

At order $j$ quantify over all symmetric $A$, all $b$, all
irreducible plane polynomials $P(t,s)$ of degree at most
$\mathcal B_j$ with $P_s\ne0$, and all lists of $n$ quotients
$z_i$ of polynomials of degree at most $\mathcal B_j$, all over
$\Qb$. For each such list consider the open part of $P=0$ where
$P_s$ and the denominators of the quotients are nonzero and
$z\in\cU_A$. If this open set is nonempty and $N_2,\ldots,N_j$
vanish throughout it, require \eqref{test} for every triple
of points of the open set.

For fixed $n,j$ the test uses only finitely many variables, each
ranging over the whole field $\Qb$.
For example, a polynomial of degree at most $\mathcal B_j$ is given
by its coefficients in the monomials $t^us^v$ with
$u+v\le\mathcal B_j$. Reducibility can be expressed by the
existence of two nonconstant factors with the same degree bound.
On the open set the differentiation rule
\[
     \frac{\dd z_i}{\dd t}=\partial_t z_i
                         -\frac{P_t}{P_s}\partial_s z_i
\]
allows us to clear all denominators in \eqref{test}. The conditions
are therefore first-order statements over an algebraically closed
field of characteristic zero, decidable by quantifier elimination.
There is no need to recognize which lists give birational maps.
Any nonconstant list defines a rational map on the smooth
projective normalization, where Theorem~\ref{constant} applies
as soon as its hypotheses hold.

\smallskip\noindent\emph{Termination.}
For $j\ge j_0(n)$ every list with nonempty open domain on which
$N_2,\ldots,N_j$ vanish identically maps generically into
$V_\infty$. The nonconstant lists among these satisfy \eqref{test} by
Theorem~\ref{constant}, and on a constant list both differentials
vanish. This works however large $\mathcal B_j$ becomes, since
Theorem~\ref{constant} places no degree restriction on the map.
It matters here that the theorem allowed algebraic parameters
without a positivity assumption. Thus the test eventually succeeds.
Stop at its first success and denote that order by $j=j(n)$.

Here is exactly what we can use at this order. Every irreducible curve over $\Qb$ in
$V_j$ of affine degree at most $\mathcal B_j$ admits the description
of Lemma~\ref{plane}. Hence \eqref{const} holds on its normalization.
A plane presentation need only be defined on a dense open set,
since the conclusion is an identity of rational differentials.
In particular we may take residues at places excluded from the
plane chart. Nothing in this assertion requires $j$ to have
reached $j_0(n)$.

\smallskip\noindent\emph{Slicing through the positive point.}
We will use two kinds of linear sections. For the bound by
$\dim_\Q L_x$ we need a curve through $x$, even when $x$ is
a singular point of the component.
For the bound by the number of moving coordinates we will instead
need a curve with a prescribed tangent at a general smooth point.
Both constructions can be carried out over $\Qb$, since for
rational data the point $x$ and the irreducible components are
defined over $\Qb$. Extending the algebraically closed ground
field to $\C$ preserves these components and their dimensions.

Let $Y$ be a positive-dimensional irreducible component through
$x$. Choose an integer $M>0$ with $MA$ integral and define
\[
             Y_i^*(z)=\prod_l z_l^{MA_{il}}(1-z_i)^{-M}.
\]
These are regular invertible functions on $\cU_A$. Near $x$
they have a useful interpretation. By \eqref{Hessian},
$Y_i^*(z)=\exp(Ma_i(z))$, so $Y^*(x)=\mathbf 1$ and
$\dl Y^*=M\omega$. Clearing denominators in $A$ in this way lets
us use algebraic level sets even though $a(z)$ is only a local
coordinate system.

Take $w\in\Z^n$ annihilating $L_x$ and put $\chi=(Y^*)^w$.
We claim $\chi=1$ on $Y$. Otherwise the level set $\chi=1$ in
$Y$ contains $x$ and has dimension at most $\dim Y-1$ there.
Cut $Y$ by $\dim Y-1$ affine hyperplanes through $x$, keeping
track of the level set at the same time. At each step choose
a hyperplane containing no positive-dimensional component
through $x$ of either current section. Each component excludes
a proper linear subspace of the choices, so this is possible.
At the end the section of $Y$ has dimension one at $x$, while
its intersection with the level set has dimension zero there.
Thus a curve component $C$ through $x$ has $\chi$ nonconstant.
Its degree is at most $\deg Y\le\mathcal B_j$ by linear section.

On the normalization of $C$ take a point above $x$. The test
gives \eqref{const}, and Lemma~\ref{tame} gives
$W_C\subset L_x\otimes_\Q\Qb$, where $W_C$ denotes the space
$W$ of this curve. Consequently
$\dl\chi=Mw^t\omega=0$ on $C$. In characteristic zero $\chi$
is constant and its value at $x$ is one, a contradiction.

Choose a basis of the annihilator of $L_x$ over $\Q$ and scale
its vectors to be integral. For each such $w$, the identity
$\chi=1$ implies $Mw^ta(z)\in2\pi i\Z$ near $x$. On a sufficiently
small neighborhood only the value zero is possible, since $a(x)=0$.
Thus the germ of $Y$ lies in the linear space $L_x\otimes_\Q\C$
in twist coordinates. These are indeed coordinates at $x$ since
the Jacobian is $H(x)\diag(1/x_i)$, which is invertible. This
proves $\dim_x V_j\le\dim_\Q L_x$.

\smallskip\noindent\emph{Slicing in a prescribed direction.}
Let $Y$ now be any positive-dimensional irreducible component
of $V_j$, whether or not it meets $x$. Put $d=\dim Y$ and let $m$
be the number of nonconstant coordinates on $Y$. Define $W_Y$
to be the constant span of the vectors $\omega_Q(v)$ for $Q$ in
the smooth locus of $Y$ and $v\in T_QY$. We claim that
\begin{equation}\label{globalrestriction}
                G(z)|_{W_Y\times W_Y}\quad\text{is constant on }Y.
\end{equation}

The test gives this statement on a curve $C$ with $W_C$ in
place of $W_Y$. It would be insufficient merely to pass a curve
through each point, since a particular $W_C$ could be smaller
than $W_Y$. The degree bound lets us choose a curve for which
the two spaces agree.

Indeed, for fixed $A$ there are only finitely many possibilities
for $W_C$ among curves of degree at most $\mathcal B_j$. On the
normalization of a projective curve of degree $e$, each coordinate
and its complement are ratios of linear forms. The divisor cut
out by either form has degree $e$, so each entry of $m_P,n_P$ in
\eqref{ord} lies between $-e$ and $e$. Thus the residue vectors
come from a finite set, as do the spaces they span.

For any space $S$ on this finite list that does not contain $W_Y$,
the condition $\omega_Q(v)\in S$ defines a proper closed subset
of the tangent bundle of the smooth locus of $Y$. It is closed
by the linear equations of $S$ and proper by the definition
of $W_Y$. The tangent bundle is irreducible, so a general
$(Q,v)$ with $v\ne0$ avoids all these subsets simultaneously.
For such a pair, every space on the list containing $\omega_Q(v)$
contains $W_Y$.

Choose $d-1$ affine hyperplanes through $Q$ whose differentials
restrict to independent forms on $T_QY$ with common kernel the
line spanned by $v$. This is possible by extending linear forms
from the tangent space to the ambient space. Each successive
section is smooth of the expected dimension at $Q$. Following
the component through $Q$ at each step gives a curve $C$ tangent
to $v$, of degree at most $\deg Y\le\mathcal B_j$. Its space
$W_C$ contains $\omega_Q(v)$, so $W_Y\subset W_C$. Conversely
$C$ meets the smooth locus of $Y$ in a dense open set and every
tangent there to the smooth curve lies in the tangent space of
$Y$. Hence $W_C\subset W_Y$.

For two fixed vectors $r,s\in W_Y$, the function $r^tG(z)s$ is
therefore constant on this curve by the test. Its differential
at $Q$ kills $v$. We have proved this for a dense open set of
pairs $(Q,v)$, so the differential vanishes identically on the
smooth locus of $Y$. In characteristic zero a rational function
on $Y$ with zero differential is constant. Taking $r,s$ from a
basis proves \eqref{globalrestriction}.

\smallskip\noindent\emph{The tangent space bound.}
At a general smooth point $Q$ put
$\widetilde U=\alpha_Q(T_QY)$. The map $\alpha_Q$ divides
coordinate increments by the nonzero coordinates of $Q$, so
$\dim\widetilde U=d$. Since $H\alpha=\omega$, we have
$H(Q)\widetilde U\subset W_Y$. The rows of $\widetilde U$
at the constant coordinates are zero. Reorder the coordinates
and drop these rows to obtain a $d$-dimensional subspace $U$
of the $m$ moving coordinates.

Take $u,v,w\in U$ and restore the zero entries to give
$\widetilde u,\widetilde v,\widetilde w$. At the chosen $Q$
set $r=H(Q)\widetilde v$ and $s=H(Q)\widetilde w$. Hold $r,s$
fixed while differentiating $r^tG(z)s$ in the tangent direction
with logarithmic coordinates $\widetilde u$. The derivative is
zero by \eqref{globalrestriction}. Since $\dd G=-G(\dd H)G$,
its value at $Q$ is $-\widetilde v^t(\dd H)\widetilde w$ in
that direction. Only the diagonal of $H$ varies, and
$\dd X_i=z_i\,\dd\log z_i/(1-z_i)^2$. On putting
$p_i=z_i/(1-z_i)^2$ at $Q$, we obtain
\begin{equation}\label{isotropic}
             \sum_{i=1}^{m}p_i u_i v_i w_i=0\qquad(u,v,w\in U).
\end{equation}
Each moving coordinate has nonzero differential at a general
point, so none of the $m$ coordinate functionals vanishes identically
on $U$. Choose $u$ outside the union of their kernels. All diagonal
entries $p_i u_i$ are now nonzero. Thus the bilinear form in $v,w$
in \eqref{isotropic} is nondegenerate on the ambient $m$-space.
The inclusion $U\subset U^\perp$ gives $d\le m-d$. This proves
both dimension bounds.

\smallskip\noindent\emph{Equality and complementary pairs.}
Suppose now that $Y$ contains $x$ and $m=2d>0$. Maximality of the
isotropic subspace will give a partition of the moving coordinates
into pairs. To identify the equation satisfied by each pair, we
first record one more consequence of \eqref{globalrestriction}.

By the slicing argument $W_Y=W_C$ for a suitable curve, so
\eqref{ord} gives a rational basis. Let $E$ have these basis
vectors as columns. The matrix $B=E^tGE$ is constant on $Y$.
We can evaluate it at $x$ even if $x$ is singular on $Y$, since
$G$ is regular there. As $E$ has real independent columns and
$G(x)$ is positive definite, $B$ is invertible. Put
$C_0=A-EB^{-1}E^t$. For any logarithmic tangent vector
$\widetilde u$ on the smooth locus, write $H\widetilde u=Ef$.
Multiplying first by $G$ and then by $E^t$ gives
$E^t\widetilde u=Bf$. Thus $f=B^{-1}E^t\widetilde u$, and
substitution gives
\begin{equation}\label{flat}
         (C_0+\diag X_i)\widetilde u=0 .
\end{equation}
The advantage of this equation is that only the diagonal varies.
We will use it after finding vectors supported on just two rows.

The identities on the smooth locus hold at the generic point
as identities on the tangent space over the function field of $Y$.
We now work over this field, so that a relation among
the coordinates at the generic point is an identity on $Y$.
Choose $u^0\in U$ with all moving entries nonzero and write
$\langle\ ,\ \rangle_0$ for the bilinear form with matrix
$\diag(p_i u_i^0)$. We have $U\subset U^\perp$ for this form.
Since both spaces have dimension $d$, they are equal. For any
$u\in U$ let $T_u=\diag(u_i/u_i^0)$. Then
\[
       \langle T_u v,w\rangle_0=\sum_i p_i u_i v_i w_i=0
             \qquad(v,w\in U)
\]
by \eqref{isotropic}. It follows that $T_u v\in U^\perp=U$.
Thus each of these diagonal operators preserves $U$.

Group the indices for which the linear forms $u\mapsto u_i/u_i^0$
on $U$ agree. Choose one $u$ separating the classes, which is
possible since there are only finitely many unequal pairs of
linear forms. If $T_u$ takes the value $\lambda$ on a given class,
the projection onto that class is
\[
                 \prod_{\mu\ne\lambda}
                     \frac{T_u-\mu I}{\lambda-\mu},
\]
with $\mu$ ranging over the other distinct values. This polynomial
in $T_u$ preserves $U$. Applied to $u^0$ it gives a nonzero vector
supported on the class. By the definition of the classes every
vector of $U$ restricts there to a multiple of that vector. These
one-dimensional spaces have disjoint supports and sum to $U$,
so there are exactly $d$ classes. A singleton would give a vector
supported on one coordinate, contradicting \eqref{isotropic}
with all three arguments equal to that vector. There are $2d$
moving coordinates, hence every class is a pair.

Fix one pair $i,l$. Rescale its supported vector to have entries
$1,c$ on the pair, where $c=u_l^0/u_i^0\ne0$, and restore the
zero rows at all fixed coordinates. Denote the corresponding
principal block of the constant matrix $C_0$ by
$\left(\begin{smallmatrix}a&b\\b&f\end{smallmatrix}\right)$.
The two rows of \eqref{flat} now read
\[
                  X_i=-a-bc,\qquad X_l=-f-b/c.
\]
Since $X_i$ varies, $b\ne0$ and $c$ is nonconstant. Substitution
of the same supported vector in \eqref{isotropic} gives
$p_i+c^3p_l=0$. Using $p_j=X_j(1+X_j)$, we obtain
\[
 (a+bc)(a+bc-1)+c^3(f+b/c)(f+b/c-1)=0 .
\]
This is a polynomial in the nonconstant rational function $c$
with constant coefficients, so all four coefficients vanish.
The constant and cubic terms give $a,f\in\{0,1\}$. The linear
and quadratic coefficients are respectively $b(2a-1+b)$ and
$b(2f-1+b)$. Hence $b=1-2a=1-2f$.

There are two possibilities. If $a=f=1$, then $b=-1$ and
$(1+X_i)(1+X_l)=1$. Evaluating at $x$ rules this out since
both factors exceed one. We must have $a=f=0$ and $b=1$, giving
$X_iX_l=1$, or $z_i+z_l=1$. This holds on every pair and proves
the equality assertion. In fact these equations, together with
the fixed coordinates, cut out an irreducible affine space of
dimension $d$. Since it contains $Y$ of the same dimension, it
is the affine closure of $Y$.
\end{proof}

\begin{corollary}[Degrees of isolated points]\label{degree}
Let $A$ be rational symmetric positive definite, $b\in\Q^n$ and
$c\in\Q$. If $x$ is isolated in $R_j(c)$, then $j\ge n$ and
\[
          [\Q(x):\Q]\le E_j=3^n n!\,\frac{j!}{(j-n)!}.
\]
For isolation in $V_j$ the same estimate holds with $j\ge n+1$.
If $x$ is isolated in $R_\infty(c)$ or $V_\infty$, its degree is
bounded solely in terms of $n$. For an independent point satisfying
the higher radial conditions we have the computable bound $E_{j(n)}$.
\end{corollary}
\begin{proof}
Isolation requires at least $n$ equations. Rationality of the
equations implies that all conjugates of an isolated point are
isolated in the same open fibre. Indeed $\sigma x_i\ne0,1$ and
$D(\sigma x)=\sigma(D(x))\ne0$ for every embedding $\sigma$.
Distinct embeddings of the joint field give distinct points.
The finite-order assertions now follow from \eqref{segre}.

The universal order $j_0(n)$ gives $V_{j_0(n)}=V_\infty$.
Intersecting with $J_1=c$ gives $R_{j_0(n)}(c)=R_\infty(c)$
as well. Thus $E_{j_0(n)}$ suffices for either full fibre, although
this argument does not compute $j_0(n)$. For independent points
Theorem~\ref{iso} gives isolation already in $V_{j(n)}$.
\end{proof}

\subsection{The geometry in small rank}
\begin{corollary}\label{geom}
Let $m$ be the number of nonconstant coordinates on a curve through
$x$ satisfying \eqref{const}. A curve with $m=1$ is impossible.
If $m=n$ or $m=n-1$, then $2\dim W\le m$. In particular, in
rank three every such curve has $\dim W=1$.
\end{corollary}
\begin{proof}
For a rational basis matrix $E$ of $W$, differentiate $E^tGE$ on
the curve. This gives
\[
 (GE)^t\diag(X_i')(GE)=0 .
\]
Retain only the $m$ rows of $GE$ indexed by nonconstant coordinates.
Their column space is totally isotropic for a nondegenerate diagonal
form over the function field. Its dimension is at most $m/2$, and
is at least one because $\alpha=G\omega$ has nonzero moving part.

For $m=n$ these columns are independent, since $G$ is invertible.
Suppose just one coordinate, say the $i$th, is constant. A loss
of column rank upon deleting row $i$ would give a nonzero vector
$y$ over the function field with $GEy$ supported on row $i$.
Since $GE$ has full column rank, we can rescale $y$ to get
$GEy=e_i$. Then $He_i=Ey$. The column $He_i=Ae_i+X_i e_i$
is constant because $z_i$ is constant. Applying a constant left
inverse of $E$ shows that $y$ is constant as well. Thus
$He_i\in W$. But Lemma~\ref{tame} implies $w^t\log x=0$ for every
$w\in W$,
whereas
\[
                 (He_i)^t\log x
          =\log(1-x_i)+\frac{x_i}{1-x_i}\log x_i<0 .
\]
This proves the assertion.
\end{proof}

\begin{theorem}\label{line}
In rank three, if $x\in V_{j(3)}$, its reduced analytic germ in
twist coordinates is either the origin or a union of at most three
distinct lines
\[
       a=th,\qquad 0\ne h\in L_x,\qquad
                       h^tG(z(th))h=\text{constant}.
\]
If $\dim_\Q L_x=1$ there is at most one line. The same alternatives
hold for $V_\infty$ and on imposing $J_1=J_1(x,b)$.
The upper bound of three is attained by modular data.
\end{theorem}
\begin{proof}
Theorem~\ref{iso} gives local dimension at most one. Each curve
component through $x$ has degree at most $\mathcal B_{j(3)}$ and satisfies
\eqref{const} by the test. By Corollary~\ref{geom} its space
$W$ is a line, defined over $\Q$ by \eqref{ord} and generated
by an $h\in L_x$ by Lemma~\ref{tame}. Since $\dd a=\omega$,
the linear forms annihilating $h$ are constant on each local
branch in twist coordinates. Indeed, on a local parameter disc of the normalization each
such linear form has derivative zero and takes the value zero
above $x$. Thus each branch lies in the line $a=th$. A proper
analytic subset of a smooth line is discrete, so the branch
fills the line germ.
Equation~\eqref{const} gives the asserted constancy. Additional
equations either preserve a line or cut its germ down to the origin.

It remains to count the directions. Along $a=th$ we have
$\dd\log z/\dd t=G(z)h$. Hence the derivative of $X_i$ is
$z_i(G(z)h)_i/(1-z_i)^2$. Differentiating the constant
$h^tG(z)h$ by $\dd G=-G(\dd H)G$ and setting $t=0$ gives
\begin{equation}\label{cubic}
                \sum_{i=1}^3 \frac{x_i}{(1-x_i)^2}
                         \big((G(x)h)_i\big)^3=0 .
\end{equation}
All directions lie in the plane $h^t\log x=0$. In the invertible
coordinates $u=G(x)h$ this cubic vanishes identically on no plane
through zero. Indeed, after permutation write the plane as
$u_3=r u_1+s u_2$. Vanishing of the two pure cubic coefficients
would require $r,s\ne0$, making the coefficient of $u_1^2u_2$
nonzero. Thus \eqref{cubic} restricts to a nonzero binary cubic
and has at most three projective roots. The examples below show
sharpness.
\end{proof}

\subsection{Three different behaviours at dependent points}
We use the abbreviation $(q)_\infty=(q;q)_\infty$.

\paragraph{One line.}
For rational $h\ne0$ and rational $\rho>0$ with $\rho(2-h^2)>1$ put
\[
 A=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix}+\rho vv^t,
 \qquad v=(h,1,-1)^t,\quad b=0.
\]
The matrix is positive definite by its principal minors. The point is
$x=(1/2,w,1-w)$ with $w=(1+2^{-h})^{-1}$, so $v\in L_x$.
In fact $L_x=\Q v$. Interchanging the last coordinates if needed,
take $h=r/s>0$ in lowest terms. The field $\Q(2^h)=\Q(2^{1/s})$
has degree $s$ by Eisenstein. The norm of $1+2^h$ is
$1-(-1)^s2^r$, an odd integer. A dependence with $2$ would
make a positive power of $1+2^h$ a positive integral power of $2$,
contradicting norms.

Writing $m=\nu_2-\nu_3$ and $i=\nu_1$, the Durfee rectangle identity
$\sum_{j-k=m}q^{jk}/((q)_j(q)_k)=1/(q)_\infty$ gives
\[
 Z(tv,\eps)=\frac1{(q)_\infty}\sum_{i\ge0}
       \frac{q^{i^2/2}}{(q)_i}
       \sum_{m\in\Z}e^{-\eps\rho(m+hi)^2/2-t(m+hi)} .
\]
The identity follows by splitting partitions at the largest rectangle
of side difference $|m|$. Completing the square and using Poisson
summation gives
\[
 \frac{Z(tv,\eps)}{Z(0,\eps)}
  =e^{t^2/(2\rho\eps)}
       \big(1+O(e^{-2\pi^2/(\rho\eps)})\big)
\]
uniformly for real $t$ near zero. Indeed each nonzero mode divided
by the zero mode has modulus $e^{-2\pi^2\ell^2/(\rho\eps)}$,
independently of $i,t$. At zero the power expansion comes from
the scalar sum $\sum_i q^{i^2/2}/(q)_i=(-q^{1/2};q)_\infty$
times $\sqrt{2\pi/(\rho\eps)}/(q)_\infty$. The eta transformation
gives $J_1=-1/16$ and $J_k=0$ for $k\ge2$.
Thus the line survives, $v^tGv=1/\rho$, and it is the whole germ
by Theorem~\ref{line}. This calculation alone makes no modularity
claim for general $h$.

\paragraph{Three lines.}
For $A=I_3$ and $b=0$ we have $x=(1/2,1/2,1/2)$ and
$L_x=\{h:\sum_i h_i=0\}$. The datum with $c=-1/16$ is modular by
\[
 q^{-1/48}(-q^{1/2};q)_\infty
             =\frac{\eta(\tau)^2}{\eta(\tau/2)\eta(2\tau)}.
\]
Euler's identity gives
$Z(a,\eps)=\prod_i(-e^{-a_i}q^{1/2};q)_\infty$.
Along each line $a=t(e_i-e_l)$ the Jacobi triple product replaces
the two affected factors by
\[
               \frac{1}{(q)_\infty}\sum_{m\in\Z}q^{m^2/2}e^{-tm}.
\]
Poisson summation gives the preceding ratio with $\rho=1$.
All three lines therefore survive even with $J_1$ fixed, and
Theorem~\ref{line} excludes a fourth. This is the specialization
$h=0$, $\rho=1$ of the matrix above, where the relation space
has gained a dimension. In rank $n$ the same construction with
$A=I_n$ and disjoint opposite pairs gives a subspace of dimension
$\lfloor n/2\rfloor$ in the fibre, showing that the uniform
dimension bound in Theorem~\ref{iso} is sharp.

\paragraph{An isolated dependent point.}
Take $A=2I_3$, $b=0$, $c=-1/20$, a product of three modular
Rogers--Ramanujan sums \cite[Theorem 3.3]{vz}. The three coordinates
coincide, so $\dim_\Q L_x=2$. Write $g(s)=(2+X(s))^{-1}$ for the
scalar inverse Hessian at twist $s$. Then $X'=X(1+X)g$, and
\[
 g''(0)=X(1+X)g(0)^5(X^2-2X-2)\ne0,
 \qquad X=X(0)=(1+\sqrt5)/2 .
\]
For a line of rational direction $h\ne0$ the second derivative
of $\sum_i h_i^2g(th_i)$ at zero would be
$g''(0)\sum_i h_i^4\ne0$. Hence there is no such line and the
point is isolated. Dependence alone does not imply motion in
the fibre.

\subsection{Keeping the first coefficient}
When modularity is the application, it is advantageous to include
$J_1=c$ from the start. Recall that
\[
 R_j(c)=V_j\cap\{J_1=c\}
\]
and let $j_{\rm fix}(n)$ be the first order $j\ge2$ at which the test
\eqref{test} succeeds with $R_j(c)$ in place of $V_j$, quantifying
also over the constant $c\in\Qb$. Equivalently, test only lists
on which $J_1$ is constant. Use exactly the same cutoff
$\mathcal B_j$. Then
\[
                    j_{\rm fix}(n)\le j(n).
\]
The component degree bound used in the proof already allows the
extra equation. Every step after the stopping test thus applies
unchanged to $R_{j_{\rm fix}(n)}(c)$. In particular the conclusions
of Theorems~\ref{iso} and~\ref{line} hold on this set. For an
independent modular point the last estimate in Corollary~\ref{degree}
can therefore be replaced by $E_{j_{\rm fix}(n)}$.

\begin{proposition}\label{jacobi}
For the tests of this section,
\[
             j(n)\ge 2n+1,\qquad j_{\rm fix}(n)\ge 2n-1.
\]
For the specialization $A=I_n$, $b=0$ alone the first successful
orders are exactly $2n+1$ and $\max(2,2n-1)$, respectively.
The second assertion allows all constant values of $J_1$.
\end{proposition}

\begin{proof}
Put $v_i=2z_i-1$, $p_l=\sum_i v_i^l$.
For $A=I_n$, $b=0$ Euler's product gives the logarithm as a sum of
$f(a_i+(m+1/2)\eps)$, $m\ge0$, where $f(u)=\log(1+e^{-u})$.
By the midpoint Euler--Maclaurin formula the even positive
coefficients vanish and
\[
 J_{2k+1}=-\frac{\mathrm B_{2k+2}(1/2)}{(2k+2)!}
                   \sum_i f^{(2k+1)}(a_i) \qquad (k\ge0).
\]
Here $\mathrm B_l$ is the Bernoulli polynomial. The prefactor is
nonzero by its Fourier series \cite[24.8.1]{dlmf}. In one variable
$f'(a)=(v-1)/2$ and $\partial_a=(1-v^2)\partial_v/2$.
Thus $J_1=(p_1-n)/48$. For $k\ge1$ the derivative in the sum
is an odd polynomial of exact degree $2k+1$ vanishing at $\pm1$.
These polynomials through index $k$ form a triangular basis of the
span of $v^{2l+1}-v$, $1\le l\le k$. Consequently
\[
 J_3=\cdots=J_{2k+1}=0\quad\Longleftrightarrow\quad
                      p_3=p_5=\cdots=p_{2k+1}=p_1 .
\]

\smallskip\noindent\emph{When the test succeeds.}
At order $2n+1$ we have
$\sum_i v_i(v_i^2-1)(v_i^2)^l=0$ for $0\le l<n$.
Group by the distinct values of $v_i^2$. Vandermonde inversion
shows that each nonzero value of $v_i$ occurs as often as its
negative, since $v_i=\pm1$ is excluded. Thus each curve lies in
one of finitely many loci given by opposite pairs and zeros.
On an opposite pair $i,r$ we have $\omega_i=-\omega_r$ and
$G_{ii}+G_{rr}=1$, since $G=\diag(1-z_i)$. These relations
and $\alpha=G\omega$ give \eqref{test} directly.

If $p_1$ is constant, order $2n-1$ suffices. Differentiate
$p_1,p_3,\ldots,p_{2n-1}$ along a curve to obtain
$\sum_i (v_i^2)^l\dd v_i=0$ for $0\le l<n$. Grouping in the
function field now shows that each nonconstant $v_i$ is paired
with its negative, with multiplicities. Constant coordinates
do not contribute to \eqref{test}.

\smallskip\noindent\emph{An obstruction through order $2n$.}
For a parameter $s$ take the monic Jacobi polynomial $Q_s$ of
degree $n$ with parameters $(-s,s)$, characterized by
\[
 (1-X^2)Q_s''+(2s-2X)Q_s'+n(n+1)Q_s=0
 \qquad\text{\cite[Table 18.8.1]{dlmf}}.
\]
Comparison of powers determines its coefficients successively,
the coefficient of $X^{n-k}$ having degree at most $k$ in $s$.
At $s=0$ its roots are simple and in $(-1,1)$ by Legendre
orthogonality. Write $v_i(s)$ for their analytic continuations.
Set $R=Q_{-s}=(-1)^n Q_s(-X)$ and $Q=Q_s$. The two differential
equations have opposite signs on the terms in $s$. Multiplying
the equation for $Q$ by $R$ and subtracting the equation for $R$
multiplied by $Q$ eliminates the terms in $n(n+1)$. The remaining
terms form a total derivative. Integrating gives
\[
        (X^2-1)(Q'R-QR')-2sQR=-2sQ(1)R(1),
\]
where the constant was evaluated at $X=1$. Divide by
$(X^2-1)QR$ and expand at infinity. As $QR$ is monic of degree
$2n$, the constant on the right first contributes at order
$X^{-2n-2}$ or later. On the other hand the roots of $R$ are
the negatives of the roots of $Q$, so
\[
 \frac{Q'}Q-\frac{R'}R
 =\sum_i\left(\frac1{X-v_i}-\frac1{X+v_i}\right)
 =2\sum_{l\ge0}p_{2l+1}X^{-2l-2}
 =\frac{2s}{X^2-1}+O(X^{-2n-2}).
\]
Comparison through $X^{-2n}$ gives
\[
                  p_1=p_3=\cdots=p_{2n-1}=s .
\]
The ordered roots trace an algebraic curve of degree at most $n!$.
Indeed the $n$ elementary symmetric equations in $s,v_1,\ldots,v_n$
have degrees at most $1,\ldots,n$ and finite fibres over $s$.
Eliminate $s=p_1$ by a linear substitution. This degree is within
$\mathcal B_j$ for every $j\ge2$.

All the roots move in the same direction at zero. At a root the
differential equation gives
$\sum_{r\ne i}1/(v_i-v_r)=(v_i-s)/(1-v_i^2)$.
Differentiating at $s=0$ gives
\[
 \sum_{r\ne i}\frac{v_i'-v_r'}{(v_i-v_r)^2}
       +\frac{1+v_i^2}{(1-v_i^2)^2}v_i'=\frac1{1-v_i^2}.
\]
Choose $i$ for which $v_i'$ is least. The sum on the left
is then nonpositive, whereas the right side is positive. Thus
even this least derivative is positive. Hence
$\dd G/\dd s$ is negative definite there, while
$\omega(\partial_s)$ is a nonzero real vector in $W$.
Constancy of $G|_{W\times W}$ is impossible. This curve lies in
$V_{2n}$ and defeats every earlier test as well.

\smallskip\noindent\emph{An obstruction with $J_1$ fixed.}
Suppose $n\ge2$. Use the same construction in degree $n-1$
at a small nonzero rational $s$. The $n-1$ roots have distinct
squares, since the constant on the right of the polynomial identity
above is nonzero, so $Q_s$ and $Q_{-s}$ have no common root.
Adjoin $v_1=1$ to these roots and consider the equations
\[
                    p_1=p_3=\cdots=p_{2n-3}=1+s .
\]
The Jacobian in $v_2,\ldots,v_n$ is invertible by Vandermonde.
Thus $v_1$ is a local parameter on a smooth curve through this
boundary point. Its degree is at most
$1\cdot3\cdots(2n-3)\le\mathcal B_j$ for all $j\ge2$.
Away from the boundary it lies in $V_{2n-2}$ with $J_1$ constant.
At $v_1=1$ the differential $\omega_1=\dd\log((1+v_1)/(1-v_1))$
has residue $-1$ and every other entry is regular. Hence $e_1\in W$
by \eqref{ord}. But $G_{11}=(1-v_1)/2$ varies, contradicting the
test. This proves both lower bounds.
\end{proof}

In rank three the first obstruction is particularly simple.
The three $v_i$ are roots of
\[
          X^3-sX^2+\frac{2s^2-3}{5}X+\frac{4s-s^3}{15}.
\]
At zero they are $0,\pm\sqrt{3/5}$, with respective derivatives
$4/9,5/18,5/18$. This illustrates why the tests can be expensive.
They examine curves away from the ordinary point. In fact at
$A=I_3$, $b=0$, $c=J_1(x,0)$, the equations $J_1=c$ and $J_3=0$
alone give $p_1=p_3=0$, hence $v_1v_2v_3=0$ and the three lines.
The lower bounds concern the specified global tests only.

\section{Uniform height and enumeration of positive points}\label{height}
Let $n\ge1$ and let $A$ range over rational symmetric positive definite
$n\times n$ matrices. Write
\begin{equation*}
 1-x_i=\prod_{j=1}^n x_j^{A_{ij}},\qquad 0<x_i<1.
\end{equation*}
Powers are positive real powers. Put $N=2n$,
$P=(x_1,\ldots,x_n,1-x_1,\ldots,1-x_n)$,
$K=\Q(x_1,\ldots,x_n)$ and $h(P)=h([1:P_1:\cdots:P_N])$,
where $h$ is absolute logarithmic Weil height.

\begin{theorem}\label{main}
For every $n$ there is an effectively computable $H_n$ such that every
point \eqref{nahm} satisfies $h(P)\le H_n$. For fixed $n,d$ there is a
terminating algorithm to list the points with $[K:\Q]\le d$ and,
for each, the rational affine equations on $A$ to be intersected with
the positive definite cone.
\end{theorem}

\paragraph{Relation to bounded height in tori.}
Let $\mathcal X\subset\G^{2n}$ be given by $x_i+y_i=1$. For an
irreducible closed subvariety $Y$ of a torus over $\Qb$,
Habegger's bounded height
theorem \cite[Corollary~1.3]{hab} bounds the height on the
intersection of $Y^{\rm oa}$ with the union of algebraic subgroups
of codimension at least $\dim Y$. Here $Y^{\rm oa}$ is obtained
by removing all positive-dimensional anomalous subvarieties.
The subgroup condition is exactly of the right size for our
problem. Clearing denominators in $(-A\mid I)$ gives $n$
independent characters taking the value one at $P$. However,
when $n\ge2$, fixing one pair $(x_i,y_i)$ through any point
of $\mathcal X$ gives a subvariety of dimension $n-1$ in a
coset of codimension two. The expected dimension is $n-2$.
Thus $\mathcal X^{\rm oa}$ is empty.

Jeon \cite[Theorem~1.4 and Sections~2--3]{jeon} restricts the
homomorphisms to those arising from Dehn filling equations and
works near the complete structure on a holonomy variety.
Here a single equation can involve all $n$ pairs. We use the
period count and compactness argument of Habegger
\cite[Lemmas~6.2--6.3]{hab}. The point specific to \eqref{nahm}
is that positivity rules out loss of rank for every map in
the compact family below, even at its boundary. This remains
true on the tangent space of any subvariety at a smooth
positive point, so the argument can be repeated on the closed
sets left over at each stage.

\subsection{A compact family of relations}
On $\mathcal X$ we write $P_i=x_i$, $P_{n+i}=y_i$ for $1\le i\le n$,
using $P$ for both a point and its coordinate functions.
Define the compact family
\[
 \mathcal C=\{C=C^t\in M_n(\R):0\le C\le I\},
 \qquad R_C=(C-I\mid C).
\]
Matrix inequalities are in the sense of positive semidefiniteness.
For $C=(I+A)^{-1}$, $C-I=-CA$. If $\ell_v(P)$ denotes the column
of $\log|P_i|_v$ at a place $v$ of $K$, then
\begin{equation}\label{places}
 R_C\ell_v(P)=0\qquad\text{at every place }v.
\end{equation}
Indeed clearing denominators in \eqref{nahm} gives equalities in
$K^\times$, so absolute values can be taken at all places.

\begin{lemma}\label{tangent}
At every positive point of $\mathcal X$, every $R_C$ with
$C\in\mathcal C$ is injective on the complex logarithmic tangent space.
\end{lemma}
\begin{proof}
Put $D_x=\diag(x_i/(1-x_i))$ at $P=(x,1-x)$. A logarithmic tangent vector is $(u,v)$ with $v=-D_xu$. In the kernel of $R_C$
one has $u=Cw$ and $v=(I-C)w$ for $w=u+v$. Hence
$u^*v=w^*C(I-C)w\ge0$. On the tangent space $u^*v=-u^*D_xu<0$
unless $u=0$, which also gives $v=0$.
\end{proof}

For the rest of this section $q$ denotes a positive integer.
Let $\mathcal M_q$ consist of all integral
$n\times N$ matrices $M$ for which
\begin{equation}\label{round}
 \|M-qR_C\|_{\max}\le\tfrac12\quad\text{for some }C\in\mathcal C.
\end{equation}
For every matrix $C$ in the family at least one such $M$ exists.
There are finitely many choices with $|M_{ij}|\le q+1$.
Write $y_M(P)=P^M$ for the $n$ monomials given by the rows.

\begin{lemma}\label{upper}
If \eqref{places} and \eqref{round} hold for the same $C$, then
$h(y_M(P))\le N h(P)$.
\end{lemma}
\begin{proof}
At $v$ the maximum of zero and the $n$ logarithms of absolute values
of the output coordinates is at most $\tfrac12\sum_i|\log|P_i|_v|$,
by subtracting $qR_C\ell_v(P)$. Sum with the usual normalized weights.
The product formula makes the right side $\sum_i h(P_i)\le Nh(P)$.
\end{proof}

The right side of the height bound is independent of $q$. The exponents in $M$ may grow linearly with
$q$, but in the height estimate only the rounding errors remain.
We will choose $q$ large enough to obtain, off a proper closed set,
an inequality $2k h(P)\le k h(P)+m h(y_M(P))+O(1)$ with $k>Nm$.
Combining the two inequalities will then bound $h(P)$.

\subsection{Counting periods and producing polynomials}\label{periods}
Fix an irreducible closed $Y\subset\mathcal X$ over $\Qb$ of dimension
$r\ge1$. Suppose it has a smooth point $P^*$ with all coordinates
real and positive. In its coordinate ring put
\[
 V_M(k,m)=\operatorname{span}_{\Qb}
 \{P^a y_M(P)^b:a\in\Z_{\ge0}^N,\ b\in\Z_{\ge0}^n,\
 |a|_1\le k,\ |b|_1\le m\}.
\]
All dimensions below are vector-space dimensions. We need uniform
bounds on the growth of these spaces for $M\in\mathcal M_q$.

\begin{lemma}\label{growth}
There exist $c_Y,C_Y>0$ such that for all sufficiently large $q$,
all $M\in\mathcal M_q$ and all sufficiently large $m$ depending on
$q,M$, one has
\[
 c_Y(qm)^r\ \le\ \dim V_M(k,m)\ \le\ C_Y(qm)^r
 \qquad (m\le k\le qm).
\]
\end{lemma}
\begin{proof}
For the upper bound, multiplication by $(P_1\cdots P_N)^{2qm}$
clears all negative exponents and is injective. The resulting functions
are restrictions of polynomials of total degree at most $(4N+1)qm$.
The Hilbert polynomial of the projective closure of $Y$ bounds their
dimension by $O_Y((qm)^r)$.

For the lower bound choose a local holomorphic parametrization $P(z)$
of $Y(\C)$ near $P^*$ with $z\in\C^r$, $P(0)=P^*$ and $P(z)$
injective. Take single-valued logarithms there. By Lemma~\ref{tangent},
for each $C\in\mathcal C$ one can select $r$ rows by a projection $\pi$
so that the derivative at zero of $\pi R_C\log P(z)$ is invertible.
For $L$ near $R_C$, the image of
\[
 z\longmapsto \pi L\log P(z)
\]
on an injective local branch contains a fixed open complex ball.
Indeed apply the inverse function theorem with parameters to
$(L,z)\mapsto (L,\pi L\log P(z))$ and restrict the image to a product
neighborhood. A finite cover of the compact family gives a common
positive lower bound on the radii. The projections and ball centers
may vary across the finite cover. For $q$ sufficiently large all
$L=M/q$ belong to this union of neighborhoods by \eqref{round}.

Let the relevant ball have center $w$ and radius at least $\rho>0$.
Each of the points
\[
 w+2\pi i a/q,\qquad a\in\Z^r,\quad \|a\|_2<\rho q/(2\pi),
\]
has a different preimage in the chart, and exponentiating after
multiplication by $q$ gives the same projected monomial value
$\exp(qw)$. There are at least $c q^r$ such preimages, with $c>0$
independent of $q,M$. They are regular points of the projected map,
so the $s\ge c q^r$ distinct preimages persist as
distinct holomorphic branches over a common open target neighborhood.

Choose an integral linear form $l(P)$ separating these $s$ points.
Such a choice avoids finitely many proper hyperplanes. The functions
\[
 l(P)^j\, y_{\pi M}(P)^b,\qquad 0\le j<s,\quad
 b\in\Z_{\ge0}^r,\quad |b|_1\le m
\]
are independent. A relation would have the form
$\sum_{j<s} l(P)^j F_j(y_{\pi M}(P))=0$. Evaluating on the $s$
branches gives an invertible Vandermonde matrix near $\exp(qw)$, so
each $F_j$ vanishes on an open set and hence identically.
For $m\ge s-1$ all these functions lie in $V_M(k,m)$ when $k\ge m$.
Their number is $s\binom{m+r}{r}$, proving the lower bound.
\end{proof}

\begin{lemma}\label{certificate}
For some $q$ and every $M\in\mathcal M_q$ there are integers $m\ge1$,
$k>Nm$ and polynomials $F_0,\ldots,F_N$ of degree at most $k$ in
$P$ and at most $m$ in $y$, with coefficients in $\Qb$, satisfying
on $Y$
\begin{equation}\label{cert}
 \begin{aligned}
  &F_0(P,y_M(P))\not\equiv0,\\
  &F_i(P,y_M(P))=P_i^{2k}F_0(P,y_M(P))
       \qquad(1\le i\le N).
 \end{aligned}
\end{equation}
Such a collection can be found by a terminating search.
\end{lemma}
\begin{proof}
Choose $J$ with $(1+1/N)^J>C_Y/c_Y$. Take $q$ large enough
for Lemma~\ref{growth} and $q\ge(N+1)3^J$. For a given $M$ choose
$m$ sufficiently large in that lemma and put $k_j=(N+1)3^jm$.
All $k_j$ for $0\le j\le J$ lie between $m$ and $qm$. Taking the
product of consecutive dimension ratios shows that for some
$k=k_j$, $0\le j<J$,
\[
  \dim V_M(3k,m)<(1+1/N)\dim V_M(k,m).
\]
Set $V=V_M(k,m)$ and $W=V_M(3k,m)$. The linear map
\[
 V\longrightarrow (W/V)^N,\qquad
 s\longmapsto (P_i^{2k}s\bmod V)_{1\le i\le N}
\]
has nonzero kernel, since the target has dimension strictly smaller
than $\dim V$. Represent a nonzero kernel element and its $N$
multiples by polynomials from the defining spans to obtain \eqref{cert}.

To find certificates one need not compute $J,c_Y,C_Y$ or the radii
of the analytic neighborhoods. At stage $L=1,2,\ldots$, test $q\le L$
and $1\le m,k\le L$ with $k>Nm$. For each $q$ enumerate the possible
integer matrices in the finite box $|M_{ij}|\le q+1$. Condition
\eqref{round} is decidable by real quantifier elimination, using
principal minors of $C$ and $I-C$. For each qualifying $M$, compute
the spaces and the kernel by polynomial reduction modulo the ideal of
$Y$ and exact linear algebra. One can clear a common monomial
denominator in all the functions in a test. Stop as soon as one $q$
has certificates for every $M\in\mathcal M_q$, allowing $m,k$ to
depend on $M$. The preceding existence proof guarantees termination.
\end{proof}

\subsection{Height descent and finite enumeration}
\begin{proof}[Proof of Theorem~\ref{main}]
We bound the heights of the Nahm points on an irreducible $Y$ over
$\Qb$, starting with $\mathcal X$ and inducting on dimension. For
dimension zero the point heights are computable up to certified upper
bounds by algebraic arithmetic. If $Y$ has no positive smooth point,
all the points of interest are in the singular locus, a proper closed
set. To decide this alternative, form the Jacobian minors over
$\Qb$ that test smoothness on $Y$. Then split the equations and
minors into real and imaginary parts and use real quantifier
elimination with the positivity conditions.

Otherwise use Lemma~\ref{certificate}. Remove from $Y$ the zero
sets of the finitely many $F_0(P,y_M(P))$ for the chosen $q$.
Their union is proper by irreducibility. At a Nahm point in the
remaining open set choose $M$ by rounding $qR_C$ for its actual $C$.
Write $y=y_M(P)$. The projective vector of the $N+1$ polynomials
in \eqref{cert} equals $[1:P_1^{2k}:\cdots:P_N^{2k}]$, giving
\[
 \begin{aligned}
 2k h(P)&=h([F_0(P,y):\cdots:F_N(P,y)])\\
         &\le k h(P)+m h(y)+c(F)\\
         &\le (k+Nm)h(P)+c(F).
 \end{aligned}
\]
The middle inequality follows place by place. For $c(F)$ one may use
the projective height of the joint coefficient vector plus the
logarithm of the maximum number of terms in any $F_i$. The last line
uses Lemma~\ref{upper}. Thus $h(P)\le c(F)/(k-Nm)$ on this part
of the open set. Taking the maximum over $M$ gives a uniform bound.

Recurse on the irreducible components of the removed closed set.
Irreducible decomposition over $\Qb$ and all polynomial operations
above are effective. The recursion is finitely branching and the
dimension strictly decreases at every step. Taking a rational upper
estimate for each of the finitely many bounds gives $H_n$. No analytic
constant from the period count is needed as input.

Finally, each $x_i$ has degree $e\le d$ and height at most $H_n$.
Its primitive integer minimal polynomial $\sum_{j=0}^e a_j T^j$
with positive leading coefficient satisfies
\begin{equation}\label{coeff}
 |a_j|\le\binom ej \exp(eH_n),
\end{equation}
by the Mahler measure formula. Take any certified integer upper
bounds for these right sides. Factor the finitely many polynomials,
isolate the real roots in $(0,1)$, form tuples and check the joint
degree by exact number-field arithmetic.

For a candidate tuple, let $g_1,\ldots,g_s$ be a multiplicative
basis of the group generated by all $2n$ coordinates of $P$. It
is free abelian because all generators are positive at the chosen
embedding. Such a basis and the exponent matrices
\[
 x_i=\prod_j g_j^{U_{ij}},\qquad 1-x_i=\prod_j g_j^{V_{ij}}
\]
are computable. For example one can use $S$-unit arithmetic, with $S$
containing the prime ideals in the fractional ideals of all coordinates.
Alternatively enumerate integer relations, testing each exactly,
while certifying nonzero minors of the matrix of logarithms at those
finite places and the archimedean places. The image of the generated
group under this logarithm map is discrete by Northcott's theorem, since bounded logarithms
bound height in the fixed field, and the kernel is trivial by positivity.
Thus the real rank equals the group rank. When the number of independent
relations and the certified rank sum to $2n$, saturate the relation
lattice and use integer normal form.

The necessary and sufficient linear condition on rational $A$ is
\begin{equation}\label{lin}
  AU=V,\qquad A=A^t.
\end{equation}
For necessity clear denominators. For sufficiency recover positive
real roots after clearing denominators. The rational affine space
in \eqref{lin} meets the positive definite cone over $\Q$ if and only
if it does so over $\R$, by openness and rational density. This last
test is decidable over the reals. It completes the exact point list.
\end{proof}

\section{The shift variables}\label{shifts}
We now fix the ordinary positive point $x$ and its matrix. The
variable in this section is $b$. We give the argument because
bounding the field and the heights would still leave an unbounded
rational shift search. For $0\ne h\in\C^n$ let $W$ be the smallest
complex linear subspace defined over $\Q$ containing $h$.

\begin{lemma}\label{dense}
Let $M>0$ be an integer with $MA$ integral, and put
\[
 \chi_i(z)=(1-z_i)^M\prod_j z_j^{-MA_{ij}}.
\]
The germ $z(th)$ is Zariski dense in the irreducible component $Y$
through $x$ of $\chi^{-1}(\exp W)$ inside
$(\C\setminus\{0,1\})^n$. For $a$ near zero in $W$, $z(a)$
parametrizes a neighborhood of $x$ in $Y$. In particular, an
identity of rational functions of $z$ along $z(th)$ holds along
all $z(a)$ with $a\in W$ near zero, wherever defined.
\end{lemma}
\begin{proof}
The set $\exp W$ is an algebraic subtorus, cut out by the integral
characters annihilating $W$. By \eqref{Hessian},
$\chi(z(a))=\exp(-Ma)$, and $\chi$ is locally invertible at $x$.
Thus $x$ is smooth in the inverse image and lies on a unique component
$Y$ of dimension $\dim W$. The curve $\exp(-Mth)$ is dense in the
subtorus in the Zariski topology. Indeed, distinct characters on the
subtorus give distinct exponents on this curve by minimality of $W$,
and distinct exponentials are linearly independent as germs. It
follows that the Zariski closure of $z(th)$ in $Y$ has dimension at
least $\dim W$, proving the assertion.
\end{proof}

\begin{lemma}\label{quadratic}
If $F(th)$ is quadratic or of lower degree as a germ in $t$, then
$F|_W$ is a polynomial of degree at most two near zero with no linear
part. Moreover $W\subset L_x\otimes_\Q\C$.
\end{lemma}
\begin{proof}
Write $G(a)$ for $G(z(a))$ in this proof. The function
$h^tG(a)h$ is constant on the line $a=th$ and hence on $W$ near
zero by Lemma~\ref{dense}. For any $w\in W$, symmetry of third
derivatives gives
\[
 D_h(h^tG(a)w)=D_w(h^tG(a)h)=0\quad(a\in W).
\]
Therefore $h^tG(a)w$ is constant on the line and, by the same density,
on $W$. In differential form notation this says on $Y$ that
\begin{equation}\label{diff}
 h^t d\log z+M^{-1}(G(0)h)^t d\log\chi=0.
\end{equation}
Indeed this holds on a local chart, hence as a rational differential
on the irreducible variety.

For nonzero rational functions $f_1,\ldots,f_l$ on an irreducible
complex variety, the vectors $c\in\C^l$ with
$\sum_i c_i\,df_i/f_i=0$ form a linear space defined over $\Q$.
To see this, take a normal projective model of the function field.
Residues along prime divisors give the integer equations
$\sum_i c_i\operatorname{ord}_D(f_i)=0$. Conversely, their kernel
is spanned over $\C$ by integral vectors. For any such vector the
corresponding product has zero divisor, hence is a nonzero constant
by normality and projectivity. This gives the differential identity.

Apply this fact to the $2n$ functions in \eqref{diff}. Project the
space of relations onto the first $n$ coordinates. The projection is
defined over $\Q$ and contains $h$, so it contains $W$. For every
$v\in W$ there is thus a constant vector $c_v$ with
$v^t d\log z+c_v^t d\log\chi=0$ on $Y$. Pulling back to $W$ gives
\[
 v^tG(a)w=M c_v^tw\qquad(v,w\in W).
\]
The restricted Hessian is constant, proving the quadratic assertion.

For real $v\in W$, this polynomial along $tv$ continues to all real
$t$ by real analyticity. For $t>0$ the dilogarithm part of $\Phi$ is
between zero and $n\pi^2/6$. Scaling $u=t y$ gives
\[
 F(tv)=t^2\sup_{y>0}(-y^tAy/2-v^ty)+O(1).
\]
Thus the linear coefficient $v^t\log x$ vanishes. Rational vectors
span $W$ because it is defined over $\Q$, proving the inclusion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fin}]
Use Corollary~\ref{degree} and Theorem~\ref{main} to list the points
in the required degree range. Keep only those for which the
coordinates $x_i$ are multiplicatively independent, using the
exponent matrix $U$ of Section~\ref{height}. For each retained point the rows
of $U$ and $V$ together span $\Q^s$ by the choice of the generators
$g_j$. Since $V=AU$, the rows of $U$ already span $\Q^s$.
Independence of the $x_i$ says these $n$ rows are independent.
Hence $s=n$ and $A=VU^{-1}$ is unique.
By Lemma~\ref{saddle} the homogeneous term of degree $k+1$ of
$J_k(x,b)$ at $b=h$ is $[t^{k+1}]F(th)$.
A nonzero common zero of these forms for $k\ge2$ would make
$F(th)$ quadratic at most, contradicting Lemma~\ref{quadratic}.

By Noetherianity finitely many of the forms have no common
projective zero. Compute them successively until this holds, testing
the standard affine charts by Gr\"obner bases over $\Q(x)$.
Homogenizing the corresponding $J_k(x,b)$ to degree $k+1$ leaves
no solutions at infinity. The affine solution set is finite since
a positive-dimensional projective variety meets every hyperplane.
Solve this finite polynomial system by algebraic arithmetic,
set $c=J_1(x,b)$, and keep rational $b,c$. Equation~\eqref{necessary}
guarantees that all modular triples with independent points were kept.
\end{proof}

\section{A persistent radial line in rank three}\label{fam:section}

The independence hypothesis of Theorem~\ref{fin} allowed us to
isolate the positive point. In the following family a rational
curve survives every radial equation for suitable shifts, and the
degree of the positive point is unbounded as the matrix varies.
For $k\ge3$ an exponentially small correction at the same
cusp rules out modularity for all the shifts that survive.

In the last two sections we write $r=n$, $B=b$, $C=c$ and use
$f_{A,B,C}(q)$ for the series in the introduction. In the coordinates
$X_i=z_i/(1-z_i)$ put $\lambda_1=J_1+r/24$ and $\lambda_j=J_j$
for $j\ge2$. For a constant $r_0$ and $J\ge1$ set
\[
 F_J(A,B,r_0)=\{X\in\C^r:D(X)\ne0,\ \lambda_1(X,B)=r_0,\
                 \lambda_j(X,B)=0\ (2\le j\le J)\}.
\]
Write $F_\infty=\bigcap_{J\ge1}F_J$. The image of $R_J(c)$ for
$c=r_0-r/24$ is the open part of $F_J$ on which $X_i\ne0,-1$
for all $i$, since the inverse is $z_i=X_i/(1+X_i)$. The two
descriptions give the same germ at the positive point.

We use the polynomials $\Psi_j(X,B)=D(X)^{3j}\lambda_j(X,B)$
of Section~\ref{effective}. The universal truncation argument
there applies also on this larger chart. Indeed, in the polynomial
ring over $\Q$ in the symmetric entries of $A$, the entries of
$B$ and $X$, and the scalar $r_0$, the ideals
\[
             (\Psi_1-r_0D^3,\Psi_2,\ldots,\Psi_J)
\]
stabilize. Enlarging $j_0(r)$ if needed, we have
$F_{j_0(r)}=F_\infty$ for every complex specialization of the
parameters, since the polynomial ideal identities specialize
before we restrict to $D\ne0$.

For an integer $k\ge2$ and $\nu,\beta\in\Q$, set
\begin{equation}\label{fam:data}
 A_k=\begin{pmatrix}
 2&k&-k\\ k&k^2&1-k^2\\-k&1-k^2&k^2
 \end{pmatrix},\qquad
 w=(1/k,1,-1)^T,\qquad
 B=k^2\nu w+\beta e_1.
\end{equation}
These matrices are obtained from Zagier's first rank-three matrix formula
\cite[\S II.3]{zagier} by taking $\alpha=k^2$ and $h=1/k$.
For suitable shifts, the original theta reduction gives modular sums
for the positive definite members with integral $h$. At $h=1/k$, a residue-class
dependence remains in that reduction.  We keep this dependence explicitly.

\subsection{The Nahm field and an exact theta reduction}

\begin{proposition}\label{fam:point}
The matrix $A_k$ is positive definite. Its Nahm point is
\[
 z^*=\left(\frac12,\frac{2^{1/k}}{1+2^{1/k}},
                       \frac1{1+2^{1/k}}\right),
\]
and its Nahm field is $\Q(2^{1/k})$, of degree $k$. Its coordinates
$X_i^*=z_i^*/(1-z_i^*)$ are $(1,2^{1/k},2^{-1/k})$.
\end{proposition}

\begin{proof}
The lower right block has eigenvalues $1$ and $2k^2-1$.
Its Schur complement in $A_k$ is
\[
 2-\frac{2k^2}{2k^2-1}
 =\frac{2(k^2-1)}{2k^2-1}>0.
\]
This proves positive definiteness and also gives
$\det A_k=2(k^2-1)$.

The Nahm equations are
\begin{align*}
 1-z_1&=z_1^2(z_2/z_3)^k,\\
 1-z_2&=z_1^kz_2^{k^2}z_3^{1-k^2},\\
 1-z_3&=z_1^{-k}z_2^{1-k^2}z_3^{k^2}.
\end{align*}
Multiplication of the last two gives $z_2+z_3=1$.  The second then
gives $z_3/z_2=z_1^{1/k}$ for positive solutions.  Substitution into
the first yields $1-z_1=z_1$, and hence the displayed point.
Its coordinates generate $\Q(2^{1/k})$, since
$2^{1/k}=z_3^{-1}-1$.  The polynomial $T^k-2$ is Eisenstein at $2$.
\end{proof}

Put $\omega=e^{2\pi i/k}$, $a=\beta+1/2$, and write
\begin{align}
 f(q)&=f_{A_k,B,0}(q),\label{fam:f}\\
 \Theta_j(q)&=\sum_{m\in\Z}\omega^{jm}q^{(m+k\nu)^2/2},
       \qquad 0\le j<k,\label{fam:theta}\\
 P_j(q)&=\sum_{n\ge0}\frac{\omega^{-jn}q^{n^2/2+\beta n}}{(q)_n}
         =(-\omega^{-j}q^a;q)_\infty.\label{fam:euler-products}
\end{align}
The last equality is Euler's identity. In particular, $P_0(q)>0$ for
$0<q<1$, for every real $\beta$.

\begin{proposition}\label{fam:reduction}
With the preceding notation,
\begin{align}
 f(q)&=\frac{q^{-k^2\nu^2/2}}{(q;q)_\infty}
 \sum_{n\ge0}\frac{q^{n^2/2+\beta n}}{(q)_n}
       \sum_{\substack{m\in\Z\\m\equiv n\; (\mathrm{mod}\;k)}}
                 q^{(m+k\nu)^2/2}\label{fam:durfee}\\
 &=\frac{q^{-k^2\nu^2/2}}{k(q;q)_\infty}
          \sum_{j=0}^{k-1}\Theta_j(q)P_j(q).\label{fam:characters}
\end{align}
Define the principal term
\begin{equation}\label{fam:principal}
 F(q)=\frac{q^{-k^2\nu^2/2}\Theta_0(q)P_0(q)}{k(q;q)_\infty}.
\end{equation}
Then, for some $\delta>0$,
\[
 f(e^{-\varepsilon})
 =F(e^{-\varepsilon})\left(1+O(e^{-\delta/\varepsilon})\right).
\]
\end{proposition}

\begin{proof}
Let
\[
 A_0=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix},
 \qquad A_k=A_0+k^2ww^T.
\]
For $n\in\Z_{\ge0}^3$, put $d=n_2-n_3$ and $m=n_1+kd$.  Then
\[
 \frac12n^TA_kn+B^Tn
 =\frac12n_1^2+\beta n_1+n_2n_3
       +\frac12(m+k\nu)^2-\frac12k^2\nu^2.
\]
For each fixed $d$, the Durfee rectangle identity gives
\[
 \sum_{\substack{n_2,n_3\ge0\\n_2-n_3=d}}
       \frac{q^{n_2n_3}}{(q)_{n_2}(q)_{n_3}}
 =\frac1{(q;q)_\infty}.
\]
For $d\ge0$ this is
$\sum_{n\ge0}q^{n(n+d)}/((q)_n(q)_{n+d})=1/(q;q)_\infty$.
It follows by decomposing a partition at its largest rectangle with
$n$ rows and $n+d$ columns \cite[Ch.~2]{andrews}.  For $d<0$ exchange the two
indices.  Summing first at fixed $n_1,d$ proves \eqref{fam:durfee}.
The character identity
$[m\equiv n\pmod k]=k^{-1}\sum_{j=0}^{k-1}\omega^{j(m-n)}$
then proves \eqref{fam:characters}.

For $q=e^{-\varepsilon}$, Poisson summation gives
\begin{equation}\label{fam:poisson}
 \Theta_j(e^{-\varepsilon})
 =\sqrt{\frac{2\pi}{\varepsilon}}
 \sum_{\ell\in\Z}
 \exp\left(-\frac{2\pi^2(\ell-j/k)^2}{\varepsilon}
              +2\pi i(\ell-j/k)k\nu\right).
\end{equation}
The $j=0$, $\ell=0$ term is $\sqrt{2\pi/\varepsilon}$, and all
other terms with $j=0$ are exponentially smaller.  For $j\ne0$,
the distance of $j/k$ from an integer is at least $1/k$.  Therefore
\[
 \Theta_j(e^{-\varepsilon})
 =O\left(\varepsilon^{-1/2}
                 e^{-2\pi^2/(k^2\varepsilon)}\right),\qquad j\ne0.
\]
The defining series gives $|P_j(q)|\le P_0(q)$ for $0<q<1$.
The relative estimate follows from \eqref{fam:characters}, with any
$0<\delta<2\pi^2/k^2$.
\end{proof}

\subsection{The curve and its coefficients at every order}

Let $\mathrm B_m(a)$ denote the Bernoulli polynomial, normalized by
\[
 \frac{te^{at}}{e^t-1}=\sum_{m\ge0}\mathrm B_m(a)\frac{t^m}{m!},
 \qquad g(u)=\log(1+e^{-u}).
\]

\begin{theorem}\label{fam:curve}
For every $k\ge2$, $\nu,\beta\in\Q$, and $x\in\C\setminus\{0,-1\}$,
\begin{align}
 D(1,x,x^{-1})&=\frac{2k^2(x+1)^2}{x},\label{fam:curve-determinant}\\
 \lambda_1(1,x,x^{-1};B)
   &=\frac{\beta^2}{4}+\frac1{16}+\frac{k^2\nu^2}{2},
                                               \label{fam:curve-lambda1}\\
 \lambda_j(1,x,x^{-1};B)
   &=-\frac{\mathrm B_{j+1}(\beta+1/2)}{(j+1)!}\,g^{(j)}(0),
                         \qquad j\ge2.\label{fam:curve-coefficients}
\end{align}
In particular,
\begin{equation}\label{fam:lambda2}
 \lambda_2=-\frac{\beta(\beta^2-1/4)}{24},
 \qquad \lambda_{2m+1}=0\quad(m\ge1)
\end{equation}
on this curve. All coefficients $\lambda_j$, $j\ge2$, vanish there if
and only if $\beta\in\{0,1/2,-1/2\}$.
\end{theorem}

\begin{proof}
For fixed $t\in\R$, multiply the summand defining $f$ by $e^{tw^Tn}$,
and call the resulting sum $f_t$. The positive twisted saddle satisfies
\[
 1-z_i=e^{tw_i}\prod_jz_j^{(A_k)_{ij}}.
\]
Multiplying the last two equations gives $z_2+z_3=1$.  The second gives
$(z_3/z_2)^{k^2}=e^tz_1^k$, and substitution into the first gives
$1-z_1=z_1$.  Thus its $X$-coordinates are
\begin{equation}\label{fam:twisted-point}
 X(t)=(1,x(t),x(t)^{-1}),\qquad
 x(t)=2^{1/k}e^{-t/k^2}.
\end{equation}

Since $w^Tn=m/k$ in the preceding reduction, $f_t$ is given by
\eqref{fam:characters} with $\Theta_j$ replaced by
\[
 \Theta_{j,t}(e^{-\varepsilon})
 =\sum_{m\in\Z}\omega^{jm}
   \exp\left(-\frac\varepsilon2(m+k\nu)^2+\frac{tm}{k}\right).
\]
Completing the square and applying Poisson summation gives
\begin{align}
 \Theta_{j,t}(e^{-\varepsilon})
 &=e^{t^2/(2k^2\varepsilon)-\nu t}
       \sqrt{\frac{2\pi}{\varepsilon}}
       \sum_{\ell\in\Z}e^{-2\pi^2(\ell-j/k)^2/\varepsilon}
       \notag\\
 &\hspace{13mm}\times
       \exp\left(2\pi i(\ell-j/k)
                     \left(k\nu-\frac{t}{k\varepsilon}\right)\right).
                                                    \label{fam:twisted-poisson}
\end{align}
The final factor has absolute value one.  The estimate in
Proposition~\ref{fam:reduction} therefore remains valid, and yields
\begin{equation}\label{fam:twisted-flat}
 f_t(e^{-\varepsilon})
 =e^{t^2/(2k^2\varepsilon)-\nu t}
       F(e^{-\varepsilon})
       \left(1+O(e^{-\delta/\varepsilon})\right).
\end{equation}

Euler's identity gives $P_0(q)=(-q^a;q)_\infty$, with $a=\beta+1/2$.
The shifted Euler--Maclaurin formula gives the full asymptotic expansion
\begin{equation}\label{fam:em-real}
 \log P_0(e^{-\varepsilon})
 \sim \frac{\pi^2}{12\varepsilon}-\beta\log2
       -\sum_{j\ge1}
          \frac{\mathrm B_{j+1}(a)}{(j+1)!}
                g^{(j)}(0)\varepsilon^j.
\end{equation}
Here $\int_0^\infty g(u)\,du=\pi^2/12$ and
$\mathrm B_1(a)=\beta$. The formula holds for every fixed real $a$.
Indeed, $g$ is smooth near zero, all its derivatives decay at
positive infinity, and a negative $a$ can also be treated by removing
finitely many factors and applying the formula to the remaining product.
Since $g'(0)=-1/2$, the coefficient of $\varepsilon$ in
\eqref{fam:em-real} is $\beta^2/4-1/48$.

The theta and eta asymptotics are
\begin{align*}
 \log\Theta_0(e^{-\varepsilon})
   &=\tfrac12\log(2\pi/\varepsilon)
                         +O(e^{-2\pi^2/\varepsilon}),\\
 \log(q;q)_\infty
   &=-\frac{\pi^2}{6\varepsilon}
       +\tfrac12\log(2\pi/\varepsilon)+\frac\varepsilon{24}
                         +O(e^{-4\pi^2/\varepsilon}).
\end{align*}
Combining these with \eqref{fam:principal} and \eqref{fam:em-real}, the
linear coefficient of $\log F(e^{-\varepsilon})$ is
\[
 \frac{\beta^2}{4}-\frac1{16}+\frac{k^2\nu^2}{2},
\]
and its coefficients of orders $j\ge2$ are the right side of
\eqref{fam:curve-coefficients}. The extra factor in
\eqref{fam:twisted-flat} changes only the leading action and constant.
By the twisted expansion of Lemma~\ref{saddle}, these coefficients
are $\lambda_1(X(t),B)-3/24$ and $\lambda_j(X(t),B)$, respectively.
This proves \eqref{fam:curve-lambda1}--\eqref{fam:curve-coefficients}
for every $x>0$.

Direct evaluation gives \eqref{fam:curve-determinant}.  All the
restricted coefficients are rational functions of $x$, so their
identities on $x>0$ extend to every $x\ne0,-1$.
Now $g''(0)=1/4$ and
$\mathrm B_3(\beta+1/2)=\beta(\beta^2-1/4)$, proving the first
formula in \eqref{fam:lambda2}.  The identity
\[
 g(u)=\log2-u/2+\log\cosh(u/2)
\]
proves the second.  For even $j\ge2$, the remaining Bernoulli
polynomials have odd index at least three and vanish at $0,1/2,1$.
Thus all the higher coefficients vanish for
$\beta\in\{0,1/2,-1/2\}$. The converse follows from $\lambda_2=0$.
\end{proof}

\begin{corollary}\label{fam:nonisolated}
Suppose $\beta\in\{0,1/2,-1/2\}$ and put
$r_0=\beta^2/4+1/16+k^2\nu^2/2$. Then, for every $J\ge1$,
\[
 \{(1,x,x^{-1}):x\in\C\setminus\{0,-1\}\}
       \subset F_J(A_k,B,r_0).
\]
The Nahm point is nonisolated in every $F_J$. In twist coordinates
the reduced analytic germ of $F_\infty$ there is exactly the line
$a=tw$. Moreover,
\[
 \Psi_1-r_0D^3,\ \Psi_j\ (j\ge2)
      \in (X_1-1,X_2X_3-1)\subset\Q[X_1,X_2,X_3].
\]
There is no bound depending only on rank for the Nahm-field degrees of
rational positive definite data satisfying all radial conditions.
\end{corollary}

\begin{proof}
Theorem~\ref{fam:curve} gives the inclusion, and
Proposition~\ref{fam:point} puts the Nahm point on the indicated curve.
By \eqref{fam:twisted-point} its germ in twist coordinates is
$a=tw$. The norm argument for the one-line example in
Section~\ref{effective}, with $h=1/k$ and $\rho=k^2$, gives
$L_{z^*}=\Q w$ independently of the shift. Theorem~\ref{line}
therefore excludes any other branch.
The ideal assertion follows from the kernel of the substitution
$(X_1,X_2,X_3)\mapsto(1,x,x^{-1})$ into $\Q[x,x^{-1}]$.
Finally the fields in Proposition~\ref{fam:point} have unbounded degree
while their rank remains three.
\end{proof}

\subsection{Rational shifts at the Nahm point}

\begin{proposition}\label{fam:all-shifts}
Let $k\ge3$ and $B\in\Q^3$. At the positive Nahm point, the two
conditions $\lambda_1(X^*,B)\in\Q$ and $\lambda_2(X^*,B)=0$ hold
if and only if
\[
 B=(k\nu+\beta,k^2\nu,-k^2\nu)^T,\qquad
 \nu\in\Q,\quad \beta\in\{0,-1/2,1/2\}.
\]
Every listed shift satisfies $\lambda_j(X^*,B)=0$ for all $j\ge2$.
\end{proposition}

\begin{proof}
Write $f_B=f_{A_k,B,0}$ and $B=B_0+t e_3$ with
\[
 B_0=(k\nu+\beta,k^2\nu,-k^2\nu)^T,\qquad t=B_2+B_3.
\]
This parametrization is unique. Put $x=2^{1/k}$ and $y=x/(1+x)$.
Proposition~\ref{fam:point} gives $X^*=(1,x,x^{-1})$. Since $x=y/(1-y)$ and
$T^k-2$ is Eisenstein, $[\Q(y):\Q]=k$.

On the plane $B_2+B_3=0$ write $f_{\nu,\beta}=f_{B_0}$. The principal
term in Proposition~\ref{fam:reduction} and the expansion in Theorem~\ref{fam:curve} give, with
$q=e^{-\varepsilon}$,
\[
 f_{\nu,\beta}(q)=
 \frac{2^{-\beta}}{k}\exp\!\left(\frac{\pi^2}{4\varepsilon}
 +\ell(\nu,\beta)\varepsilon+m(\beta)\varepsilon^2
 +O(\varepsilon^3)\right),
\]
where
\[
 \ell(\nu,\beta)=\frac{k^2\nu^2}{2}+\frac{\beta^2}{4}-\frac1{16},
 \qquad m(\beta)=-\frac{\beta(\beta^2-1/4)}{24}.
\]
At $t=-1$ set $\nu'=\nu-1+k^{-2}$, $\beta'=\beta-k^{-1}$ and
$d=k^2/2-k^2\nu-1$. Then
\begin{equation}\label{fam:shift-split}
 f_{B_0-e_3}=f_{\nu,\beta}+q^d f_{\nu',\beta'}.
\end{equation}
Indeed, subtraction of $f_{B_0}$ introduces $1-q^{n_3}$ in the
summand for $f_{B_0-e_3}$. Cancel the last denominator factor and
replace $n_3$ by $n_3+1$. The resulting shift is $B_0-e_3+A_k e_3$,
which has parameters $(\nu',\beta')$.

Let $L(t)=\lambda_1(X^*,B_0+t e_3)-1/8$, the linear coefficient
of $\log f_{B_0+t e_3}(e^{-\varepsilon})$. The ratio of the leading
amplitudes of the second and first terms of \eqref{fam:shift-split} is
$2^{\beta-\beta'}=x$. Hence, with
$\Delta=\ell(\nu',\beta')-d-\ell(\nu,\beta)\in\Q$, one has
\[
 L(0)=\ell(\nu,\beta),\qquad L(-1)=L(0)+y\Delta.
\]
The order-one Wick formula makes $L(t)$ quadratic in $t$, with
quadratic coefficient $G_{33}/2$. Indeed, the only quadratic shift term at order one in the Wick expansion of Lemma~\ref{saddle} is $\tfrac12 B^TGB$. Using \eqref{fam:curve-determinant} and the $(3,3)$ cofactor of $A_k+\operatorname{diag}(1,x,x^{-1})$ gives
\[
 G_{33}=\frac{x(2k^2+3x)}{2k^2(1+x)^2}
        =y-\left(1-\frac{3}{2k^2}\right)y^2.
\]
Interpolation at $t=0,-1$ now yields
\begin{equation}\label{fam:first-interpolation}
 L(t)=L(0)-ty\Delta+\frac{t(t+1)}{2}
             \left[y-\left(1-\frac{3}{2k^2}\right)y^2\right].
\end{equation}
If $L(t)\in\Q$, the coefficient of $y^2$ must vanish, since
$1,y,y^2$ are linearly independent over $\Q$. Thus $t=0$ or $t=-1$.

Suppose $t=-1$. Rationality of $L(-1)$ forces $\Delta=0$, so the two
summands of \eqref{fam:shift-split} have equal linear logarithmic
coefficients. Factor out their common exponential through order one.
The coefficient of $\varepsilon^2$ in the logarithm of their sum is
then the weighted average
\[
 \lambda_2(X^*,B_0-e_3)
 =\frac{m(\beta)+x\,m(\beta-1/k)}{1+x}.
\]
Both values of $m$ are rational and $x$ is irrational. Vanishing
would require $\beta$ and $\beta-1/k$ both to lie in
$\{-1/2,0,1/2\}$. The least positive distance between two elements of
this set is $1/2$, whereas $1/k<1/2$.

It follows that $t=0$. Theorem~\ref{fam:curve} then gives exactly the three
values of $\beta$ in the statement and the vanishing at all higher
orders.
\end{proof}

\subsection{The principal term and its modular normalization}

For $\nu\in\Q$ and $\beta\in\{0,\pm1/2\}$ in \eqref{fam:data}, define
\begin{equation}\label{fam:normalization}
 C_\beta=\frac{\beta^2}{4}-\frac1{48},\qquad
 C=C_\beta-\frac1{24}+\frac{k^2\nu^2}{2}.
\end{equation}
Thus $C_0=-1/48$ and $C_{1/2}=C_{-1/2}=1/24$.
In fact the three modular factors are explicit. Splitting the
Euler products into even and odd factors gives
\[
 q^{C_\beta}P_0(q)=
 \begin{cases}
 \eta(\tau)^2/(\eta(2\tau)\eta(\tau/2)),&\beta=0,\\
 \eta(2\tau)/\eta(\tau),&\beta=1/2,\\
 2\eta(2\tau)/\eta(\tau),&\beta=-1/2 .
 \end{cases}
\]
Since $\Theta_0$ has weight $1/2$ and
\[
 \frac{q^{-1/24}}{(q;q)_\infty}=\frac1{\eta(\tau)},
 \qquad q=e^{2\pi i\tau},
\]
the function $q^CF$ is modular of weight zero on a finite-index
subgroup after taking the kernel of a finite-order character.
The nonprincipal terms determine whether the original sum is modular.

\subsection{Nonmodularity for every \texorpdfstring{$k\ge3$}{k >= 3}}

\begin{theorem}\label{fam:nonmodularity}
For every integer $k\ge3$ and every $(B,C')\in\Q^3\times\Q$, the
Nahm sum $f_{A_k,B,C'}$ is nonmodular.
\end{theorem}

\begin{proof}
Suppose that $f_{A_k,B,C'}$ is modular.
The radial conditions \eqref{necessary} and Proposition~\ref{fam:all-shifts} give
$B=k^2\nu w+\beta e_1$ with $\beta\in\{0,\pm1/2\}$.
The order-one condition forces $C'=C$ as in \eqref{fam:normalization},
so the principal term $q^CF$ is modular.

Let $E=f-F$ and $s_j=-\omega^{-j}$. By \eqref{fam:characters},
\begin{equation}\label{fam:remainder}
 E(q)=\frac{q^{-k^2\nu^2/2}}{k(q;q)_\infty}
          \sum_{j=1}^{k-1}\Theta_j(q)(s_jq^a;q)_\infty,
 \qquad a=\beta+1/2.
\end{equation}
For $d_j=\min(j/k,1-j/k)<1/2$, the Poisson expansion
\eqref{fam:poisson} has one leading term, of absolute value
\[
 \sqrt{2\pi/\varepsilon}\,
             e^{-2\pi^2d_j^2/\varepsilon}.
\]
Its phase is $e^{-2\pi ij\nu}$ when $j<k/2$, and
$e^{2\pi i(k-j)\nu}$ when $j>k/2$.  The elementary dilogarithm
identity on the unit circle gives
\[
 \operatorname{Re}\Li(s_j)=-\frac{\pi^2}{12}+\pi^2d_j^2.
\]
For $|s|=1$, $s\ne1$ and $a\in\{0,1/2,1\}$, shifted
Euler--Maclaurin summation gives
\[
 (s e^{-a\varepsilon};e^{-\varepsilon})_\infty
 =(1-s)^{1/2-a}\exp\left(-\frac{\Li(s)}{\varepsilon}\right)
       (1+O(\varepsilon)).
\]
Indeed, with the logarithm continued from $s=0$, the function
$h(u)=\log(1-se^{-u})$ is smooth for $u\ge0$ and its derivatives
decay exponentially. Its integral is $-\Li(s)$ by radial continuation
from $|s|<1$, and the constant term in the summation formula is
$(1/2-a)h(0)$. Combining this estimate with the Poisson and eta
asymptotics gives the real exponential rate
\begin{equation}\label{fam:rates}
 R_j=\frac{\pi^2}{4}-3\pi^2d_j^2
\end{equation}
for the $j$th summand of \eqref{fam:remainder}.

If $k$ is even, the middle index $j=k/2$ has $s_j=1$ and is treated
separately. For $a=0$ its product is zero. For $a=1$ the ratio
$(q^a;q)_\infty/(q;q)_\infty$ equals one, and for $a=1/2$ it is
$O(\varepsilon^{1/2})$, by the eta asymptotic applied at $q^{1/2}$
and $q$. The middle theta is
$O(\varepsilon^{-1/2}e^{-\pi^2/(2\varepsilon)})$.
Thus this contribution has real exponential rate at most $-\pi^2/2$,
strictly below the maximum in \eqref{fam:rates}.

For every $k\ge3$ the largest rate among the nonprincipal characters
occurs precisely at $j=1,k-1$. Put
\begin{align}
 \vartheta&=\pi-2\pi/k,\qquad s=e^{i\vartheta},\qquad
 \kappa=\operatorname{Im}\Li(s),\notag\\
 R&=\frac{\pi^2}{4}-\frac{3\pi^2}{k^2},\qquad
 c=\frac1k e^{-2\pi i\nu}(1-s)^{-\beta}.\label{fam:oscillation-data}
\end{align}
The two dominant summands are complex conjugates, with nonzero
coefficient $c$.  The other summands are exponentially smaller.
Consequently
\begin{equation}\label{fam:oscillation}
 E(e^{-\varepsilon})
 =e^{R/\varepsilon}
       \left(2\operatorname{Re}\left(c e^{-i\kappa/\varepsilon}\right)
                       +O(\varepsilon)\right).
\end{equation}

Here $\kappa>0$. Indeed $\kappa=\operatorname{Cl}_2(\vartheta)$,
where $0<\vartheta<\pi$, and
\[
 \operatorname{Cl}_2(\theta)=\sum_{n\ge1}\frac{\sin(n\theta)}{n^2},
 \qquad \operatorname{Cl}_2'(\theta)
                      =-\log(2\sin(\theta/2)).
\]
This derivative is positive on $(0,\pi/3)$ and negative on
$(\pi/3,\pi)$, while both endpoint values at $0$ and $\pi$ are zero.
The function is therefore positive throughout $(0,\pi)$.

Write $\phi=\arg c$. For sufficiently large integers $n$, set
\[
 \varepsilon_n^+=\frac{\kappa}{\phi+2\pi n},\qquad
 \varepsilon_n^-=\frac{\kappa}{\phi+(2n+1)\pi}.
\]
Equation~\eqref{fam:oscillation} implies
\[
 e^{-R/\varepsilon_n^\pm}E(e^{-\varepsilon_n^\pm})
                         \longrightarrow\pm2|c|.
\]
Thus the real-valued function $E(e^{-\varepsilon})$ changes sign,
and has zeros, arbitrarily close to $\varepsilon=0$.

If $q^Cf$ were modular, then $q^CE=q^Cf-q^CF$ would be modular
on the intersection of finite-index subgroups on which both
characters are trivial.  It would be meromorphic at the cusp zero.
A nonzero function meromorphic at that cusp has a convergent Fourier
expansion with a first nonzero term and is nonzero along
$\tau=i\varepsilon/(2\pi)$ for all sufficiently small
$\varepsilon>0$. This contradicts the zeros just obtained.
\end{proof}

\begin{remark}
The same zeros exclude a modular form of any fixed weight for the
normalized remainder. The additional power of $\varepsilon$ at a cusp
preserves eventual nonvanishing. The obstruction to modularity in
this family is therefore already visible at $q=1$, although it is
invisible to every coefficient of the ordinary power-series expansion.
\end{remark}

\begin{remark}[The Bloch-group condition and the oscillation frequency]\label{fam:bloch}
Put $K_k=\Q(2^{1/k})$ and $s=2^{1/k}/(1+2^{1/k})$. The
distinguished Bloch element is represented by
\[
 \xi_k=[1/2]+[s]+[1-s].
\]
This formal sum lies in the Bloch kernel, since its boundary is
\[
 \delta(\xi_k)
 =\tfrac12\wedge\tfrac12
       +s\wedge(1-s)+(1-s)\wedge s=0.
\]
In the convention of \cite[\S1.1]{cgz}, the relations
$[x]+[1-x]=[0]$ and $3[0]=0$ imply $2[1/2]=[0]$ and hence
\[
 2\xi_k=[0]+2[0]=0\qquad\text{in }B(K_k).
\]
Thus the positive-point torsion condition holds for every $k\ge2$.
For the shifts in \eqref{fam:data} with $\beta\in\{0,\pm1/2\}$,
Theorem~\ref{fam:curve} supplies every radial condition. The fields
$K_k$ therefore have unbounded degrees even under both conditions.

For $k\ge3$ the frequency $\kappa$ in \eqref{fam:oscillation-data} is a
regulator at a different solution. Put $\rho=e^{-2\pi i/k}$,
$s_0=-\rho$ and $u=1/(1+\rho)$. Choose a $k$th root $h$ of $\rho/u$
with $h\ne-1$. Then
\[
 (z_1,z_2,z_3)=\left(u,\frac{h}{1+h},\frac1{1+h}\right)
\]
solves the same Nahm equations. Indeed, $z_2+z_3=1$,
$u^2h^k=u\rho=1-u$ and $u^kh^{k^2}=\rho^k=1$. The
Bloch--Wigner dilogarithm satisfies $D_{\rm BW}(1-z)=-D_{\rm BW}(z)$
and $D_{\rm BW}(1/(1-z))=D_{\rm BW}(z)$ \cite[\S I.3]{zagier}. Hence
\[
 \sum_{i=1}^3D_{\rm BW}(z_i)
  =D_{\rm BW}(u)=D_{\rm BW}(s_0)
  =\operatorname{Im}\Li(s_0)=\kappa>0,
\]
where $|s_0|=1$ gives the penultimate equality. This complex solution
lies outside the Galois orbit of the distinguished point, whose first
coordinate is $1/2$.
\end{remark}

\subsection{All modular shifts for \texorpdfstring{$k=2$}{k = 2}}

\begin{proposition}\label{fam:k2}
For $k=2$, $\nu,\beta\in\Q$, and $B$ as in \eqref{fam:data}, a
modular normalization exists exactly for the entries in the table.
\[
\begin{array}{c|c|c}
 \beta&\text{condition on }\nu&C'\\ \hline
 -1/2&\nu\in\Q&2\nu^2\\
 0&\nu\in\Q&2\nu^2-1/16\\
 1/2&\nu\equiv1/4\pmod{1/2}&2\nu^2.
\end{array}
\]
The first two cases are specializations of Cao--Wang
\cite[Theorem~1.1]{caowang26}, with $\alpha=4$ and $h=1/2$.
\end{proposition}

\begin{proof}
Equation~\eqref{fam:lambda2} first restricts $\beta$ to the three
listed values. Write $\Theta=\Theta_0$ and
$\Theta_1=\sum_m(-1)^m q^{(m+2\nu)^2/2}$. For $\beta=-1/2$,
the nonprincipal Euler product is $(1;q)_\infty=0$, whereas
$(-1;q)_\infty=2(-q;q)_\infty$. Formula~\eqref{fam:characters}
therefore gives
\begin{equation}\label{fam:k2-minus}
 q^{2\nu^2}f(q)=\Theta(q)\frac{\eta(2\tau)}{\eta(\tau)^2}.
\end{equation}
For $\beta=0$, the same formula and elementary eta products give
\begin{equation}\label{fam:k2-zero}
 q^{2\nu^2-1/16}f(q)
 =\frac12\left(
 \Theta(q)\frac{\eta(\tau)}{\eta(2\tau)\eta(\tau/2)}
 +\Theta_1(q)\frac{\eta(\tau/2)}{\eta(\tau)^2}\right).
\end{equation}
For example the two product identities used here are
\begin{align*}
 \frac{(-q^{1/2};q)_\infty}{(q;q)_\infty}
 &=q^{1/16}\frac{\eta(\tau)}{\eta(2\tau)\eta(\tau/2)},\\
 \frac{(q^{1/2};q)_\infty}{(q;q)_\infty}
 &=q^{1/16}\frac{\eta(\tau/2)}{\eta(\tau)^2}.
\end{align*}
The theta series have weight $1/2$, and the eta quotients in
\eqref{fam:k2-minus}--\eqref{fam:k2-zero} have weight $-1/2$.
Each resulting weight-zero term transforms by a finite-order
character on a suitable finite-index subgroup. Taking the
intersection of the kernels gives one finite-index subgroup on
which both right sides are modular functions.

For $\beta=1/2$ the exact formula is
\begin{equation}\label{fam:k2-plus}
 q^{2\nu^2}f(q)
 =\frac12\Theta(q)\frac{\eta(2\tau)}{\eta(\tau)^2}
       +\frac12\Theta_1(q).
\end{equation}
The theta $\Theta_1$ vanishes identically exactly when
$\nu\equiv1/4\pmod{1/2}$. Indeed two indices can have equal
exponents only when $m+m'=-4\nu$. Their signs are opposite exactly
when this integer is odd. In that case all terms cancel in pairs.
Otherwise the smallest occurring exponent has a nonzero coefficient.

If a modular normalization exists, the radial conditions \eqref{necessary}
force $C'=2\nu^2$. The first term of \eqref{fam:k2-plus} is modular
of weight zero. If $\Theta_1\ne0$, the second term cannot also be
modular of weight zero. On a common finite-index subgroup it transforms
with weight $1/2$, so invariance under a matrix
$\left(\begin{smallmatrix}1&0\\N&1\end{smallmatrix}\right)$ with
$N>0$ would give
\[
 \Theta_1(\tau)=\chi(\gamma)(N\tau+1)^{1/2}\Theta_1(\tau),
\]
an impossibility for a nonzero function. Such a matrix belongs to every
finite-index subgroup for a suitable positive $N$. This proves the
remaining necessity. Sufficiency when $\Theta_1=0$ is immediate.
\end{proof}

\begin{theorem}\label{fam:k2-off}
Let $B=(B_1,B_2,B_3)^T\in\Q^3$ satisfy $B_2+B_3\ne0$, and let
$C\in\Q$. Then $f_{A_2,B,C}$ is modular if and only if
\[
 B=(-3/8,-3/4,-1/4)^T,\qquad C=1/128.
\]
Together with Proposition~\ref{fam:k2}, this gives all modular triples
for the matrix $A_2$.
\end{theorem}

\begin{proof}
Put $t=B_2+B_3$ and write
\[
 B=(2\nu+\beta,4\nu,-4\nu+t)^T,\qquad x=\sqrt2,\qquad y=2-\sqrt2.
\]
Thus $y=x/(1+x)$ and $y^2=4y-2$. As in the proof of
Proposition~\ref{fam:all-shifts}, write $L(t)=\lambda_1(X^*,B)-1/8$
and $\ell(\nu,\beta)=2\nu^2+\beta^2/4-1/16$. The interpolation
formula \eqref{fam:first-interpolation} holds for $k=2$ as well.
Only the subsequent linear independence argument used $k\ge3$.
Here $G_{33}=5/4-3y/2$ and $\Delta=\nu-\beta/4+3/16$, so
\[
 L(t)=\ell(\nu,\beta)+\frac58t(t+1)
       -ty\left(\nu-\frac{\beta}{4}+\frac3{16}+\frac34(t+1)\right).
\]
Since $t\ne0$ and $y$ is irrational, $L(t)\in\Q$ forces
\begin{equation}\label{fam:k2-first}
 \nu=\frac{\beta}{4}-\frac{3t}{4}-\frac{15}{16}.
\end{equation}

Put $s=2\beta$, $n=-t$, $S=s(s-1)$ and $v=y(1-y)$.
On \eqref{fam:k2-first} the function
$P(s,n)=-192\lambda_2(X^*,B)$ is a polynomial of total degree at
most three by Lemma~\ref{saddle}. We shall need its values
at $n=0,1$ and three further values to determine it exactly.

To evaluate at nonnegative integers $j$, let
$\mathcal H_j(\nu,\beta)=f_{A_2,(2\nu+\beta,4\nu,-4\nu-j)^T,0}$ and write
$Q_j(s,d)$ for $-192$ times the quadratic coefficient of
$\log \mathcal H_j(\nu,\beta)$ at $q=e^{-\varepsilon}$, where
$d=16\nu-4\beta+3$. Thus $P(s,j)=Q_j(s,12(j-1))$.
The plane formula \eqref{fam:lambda2} gives $Q_0(s,d)=(s+1)S$.
Shifting the third index as in \eqref{fam:shift-split} gives
\[
 \mathcal H_j(\nu,\beta)=\mathcal H_{j-1}(\nu,\beta)
   +q^{2-4\nu-j}\mathcal H_{j-1}(\nu-3/4,\beta-1/2).
\]
The two leading amplitudes have ratio $1:\sqrt2$, by induction
from the plane amplitude $2^{-\beta}/2$. Their relative weights are
therefore $1-y,y$. By \eqref{fam:first-interpolation}, subtracting the linear
logarithmic coefficient of the first summand from that of the second
gives $[d+(j-1)(16-10y)]/16$.
For the quadratic logarithmic coefficient, add half the weighted
variance of these linear coefficients to the weighted average of the
quadratic coefficients. This gives
\begin{equation}\label{fam:k2-small-recurrence}
 \begin{split}
 Q_j(s,d)={}&(1-y)Q_{j-1}(s,d)+yQ_{j-1}(s-1,d-10)\\
 &-\tfrac38 v[d+(j-1)(16-10y)]^2.
 \end{split}
\end{equation}

In particular $P(s,0)=(s+1)S$ and $P(s,1)=(s+1-3y)S$, since
$d=0$ at $j=1$ and $(s-1)^3-(s-1)-(s^3-s)=-3s(s-1)$.
Subtracting the linear interpolant leaves a multiple of $n(n-1)$.
The degree bound gives the factorization
\begin{equation}\label{fam:k2-cubic}
 P(s,n)=(s+1-3ny)S+n(n-1)(U+xV),
\end{equation}
where $U,V$ are affine in $s,n$ over $\Q$ and $x=\sqrt2$.
To determine $W=U+xV$ we need just three evaluations. For example,
$Q_1(s,d)=(s+1-3y)S-\tfrac38 vd^2$. Use this expression in
\eqref{fam:k2-small-recurrence} at $(s,d)=(0,12),(1,12)$ for
$j=2$, and apply the recurrence once more at $(0,24)$ for $j=3$.
Since $S=0$ at $s=0,1$, division by $j(j-1)$ gives
\[
\begin{array}{c|rr}
 (s,j)&U(s,j)&V(s,j)\\ \hline
 (0,2)&-519/2&165\\
 (1,2)&-483/2&153\\
 (0,3)& 105/2&-70
\end{array}
\]
Subtracting the first row from the other two determines both
linear parts. Thus
\[
 U=18s+312n-1767/2,\qquad V=-12s-235n+635 .
\]
The sole denominator is a power of two, so we may reduce modulo $11$
to obtain
\[
 U\equiv-4s+4n+2,\qquad V\equiv-s-4n-3\pmod{11}.
\]

Suppose $n\ne0,1$. Since $y=2-x$, the two rational components of
$P=0$ in \eqref{fam:k2-cubic} give the conics
\[
 f=3S+(n-1)V=0,\qquad g=3nU-(s+1-6n)V=0.
\]
Modulo $11$ we have $4g-f= nU+(n-4s-3)V-3S$, so substitution gives
\[
 4g-f\equiv(s-2)^2+4^2\pmod{11}.
\]
To include arbitrary rational denominators, write
$(s,n)=(a/c,b/c)$ with $\gcd(a,b,c)=1$.
Homogenizing the identity gives $(a-2c)^2+(4c)^2\equiv0\pmod{11}$.
Since $-1$ is a quadratic nonresidue modulo $11$, this forces
$a\equiv c\equiv0$. The homogenization of $f$ then gives
$-4b^2\equiv0$, contrary to primitivity.

As $t\ne0$, only $n=1$ remains. Here $P(s,1)=(s+1-3y)s(s-1)$.
The first factor is irrational, so $s=0$ or $1$. Thus $t=-1$,
$\beta=0$ or $1/2$, and \eqref{fam:k2-first} gives
$\nu=\beta/4-3/16$.
The two candidates are
\[
 (\nu,\beta)=(-3/16,0),\qquad(-1/16,1/2).
\]
For both, $\Delta=0$ and $C=L(-1)=\ell(\nu,\beta)=1/128$ is forced
by the radial conditions \eqref{necessary}. With $\delta=1-4\nu$ the index
shift gives
\[
 q^C \mathcal H_1(\nu,\beta)
 =q^C \mathcal H_0(\nu,\beta)+q^{C+\delta}\mathcal H_0(\nu-3/4,\beta-1/2).
\]
Since $\Delta=0$, the two exponents on the right are precisely
$\ell(\nu,\beta)$ and $\ell(\nu-3/4,\beta-1/2)$.
For $\beta=0$ this reads
\[
 q^{1/128}\mathcal H_1(-3/16,0)
   =q^{1/128}\mathcal H_0(-3/16,0)+q^{225/128}\mathcal H_0(-15/16,-1/2).
\]
Both terms are modular by Proposition~\ref{fam:k2}, hence so is their
sum on the common kernel of the characters. For $\beta=1/2$ the second
term is modular, but $\nu=-1/16$ fails the congruence for the first.
Subtracting the second term rules out modularity of their sum.
Thus only $B=(-3/8,-3/4,-1/4)^T$ remains.
\end{proof}

Both candidates on $B_2+B_3=-1$ satisfy the radial conditions at every
order. Indeed, for each candidate the two normalized summands above
have a common leading exponential $e^{\pi^2/(4\varepsilon)}$, positive
amplitudes and vanishing power-series corrections by
Theorem~\ref{fam:curve}. For the excluded candidate the nonzero
weight-$1/2$ theta term in \eqref{fam:k2-plus} detects the failure
of modularity.

\section{A modular Nahm field of degree sixteen}\label{rankfour:section}

We determine the Nahm field of two successive Vlasenko--Zwegers
lifts of the Rogers--Ramanujan sum. In the block order used here the
lift of a rank-$r$ datum $(A,B,C)$ has
\[
 \mathcal L(A)=\begin{pmatrix}I_r&I_r\\ I_r&2A\end{pmatrix},
 \qquad B'=\binom{e/2}{2B},\qquad C'=2C+\frac r{24},
\]
where $e=(1,\ldots,1)^T\in\Q^r$. The lift identity of Vlasenko and Zwegers
\cite[Theorem~4.3]{vz} reads
\begin{equation}\label{rankfour:vz-lift}
 f_{\mathcal L(A),B',C'}(q)
 =\left(\frac{\eta(2\tau)}{\eta(\tau)}\right)^r f_{A,B,C}(q^2).
\end{equation}

Two lifts of the Rogers--Ramanujan datum give the matrix and shift
\begin{equation}\label{rankfour:data}
 A^{(4)}=\begin{pmatrix}
 1&0&1&0\\
 0&1&0&1\\
 1&0&2&2\\
 0&1&2&8
 \end{pmatrix},\qquad
 B^{(4)}=(1/2,1/2,1,0)^T.
\end{equation}
Write
\[
 G(q)=\sum_{n\ge0}\frac{q^{n^2}}{(q;q)_n}
      =\frac1{(q;q^5)_\infty(q^4;q^5)_\infty},
 \qquad \mathcal R(\tau)=q^{-1/60}G(q).
\]
The first Rogers--Ramanujan identity gives the product
\cite{andrews}. For the modularity of $\mathcal R$ on a finite-index
subgroup see \cite[\S II.3, (23)]{zagier}.

\begin{theorem}\label{rankfour:main}
The matrix $A^{(4)}$ is positive definite and indecomposable under
simultaneous row and column permutation. Its Nahm field is
\begin{equation}\label{rankfour:field}
 K=\Q(v,\sqrt2),\qquad [K:\Q]=16,
\end{equation}
where $v$ is the unique positive root of $v^8+v^4-1=0$. The Nahm sum
\begin{equation}\label{rankfour:modular}
 f_{A^{(4)},B^{(4)},1/10}(q)
 =\frac{\eta(2\tau)\eta(4\tau)}{\eta(\tau)^2}\,
       \mathcal R(4\tau)
\end{equation}
is modular.
\end{theorem}

\begin{proof}
The leading principal minors of $A^{(4)}$ are $1,1,1,3$, so it is positive
definite. The graph joining $i$ and $j$ when $i\ne j$ and $(A^{(4)})_{ij}\ne0$
is connected, which proves indecomposability.

Start from $((2),0,-1/60)$, whose modular function is $\mathcal R$.
The first lift has matrix $\left(\begin{smallmatrix}1&1\\1&4\end{smallmatrix}\right)$,
shift $(1/2,0)^T$ and normalization $1/120$. The second has the data
\eqref{rankfour:data} and normalization $1/10$. Two applications of
\eqref{rankfour:vz-lift} give \eqref{rankfour:modular}. Since
$\eta(2\tau)/\eta(\tau)=q^{1/24}(-q;q)_\infty$, the corresponding
unnormalized product is
\begin{equation}\label{rankfour:euler-product}
 f_{A^{(4)},B^{(4)},0}(q)
 =(-q;q)_\infty^2(-q^2;q^2)_\infty G(q^4).
\end{equation}

To compute the field, consider first a single lift. Let $z=(z_i)$ be the positive Nahm point of $A$ and assume that
$\mathcal L(A)$ is positive definite. Write $(p,v)$ for its positive
Nahm point. The first block of equations gives $p_i=(1+v_i)^{-1}$.
The second block becomes
\[
 1-v_i^2=\prod_j (v_j^2)^{A_{ij}},
\]
so uniqueness gives $v_i^2=z_i$. In particular, writing $K(A)$ for
the Nahm field of $A$, we have
\begin{equation}\label{rankfour:lift-field}
 K(\mathcal L(A))=K(A)(\sqrt{z_1},\ldots,\sqrt{z_r}).
\end{equation}

The rank-one Nahm point is $\alpha=(\sqrt5-1)/2$, satisfying
$1-\alpha=\alpha^2$. At the first lift the coordinates are
$((1+\sqrt\alpha)^{-1},\sqrt\alpha)$. By \eqref{rankfour:lift-field},
the second lifted field is $\Q(u,v)$, where $u,v>0$ satisfy
\[
 v^4=\alpha,\qquad u^2=(1+v^2)^{-1}.
\]
In particular $v^8+v^4-1=0$. The polynomial relation implies
\[
 (1+v^6)^2=2v^4(1+v^2),\qquad
 u=\frac{\sqrt2\,v^2}{1+v^6}.
\]
It follows that $\Q(u,v)=\Q(v,\sqrt2)$, proving the field description.

Put $t=v^2$. The norm of $\alpha$
from $\Q(\sqrt5)$ to $\Q$ is $-1$, so $\alpha$ is not a square in
$\Q(\sqrt5)$. Thus $t^2=\alpha$ gives $[\Q(t):\Q]=4$, with minimal
polynomial $T^4+T^2-1$. The norm of $t$ from this quartic field is
again $-1$, so $t$ is not a square there. Since $v^2=t$, we obtain
$[\Q(v):\Q]=8$ and the irreducibility of
\[
 p(T)=T^8+T^4-1.
\]

It remains to show that $\sqrt2\notin\Q(v)$. Modulo $11$,
\[
 p(4)=0,\qquad p'(4)=10.
\]
Hensel's lemma gives a root of $p$ in $\Q_{11}$, and hence an embedding
$\Q(v)\hookrightarrow\Q_{11}$. The residue $2$ is not a square
modulo $11$, so it is not a square in $\Q_{11}$. Consequently
$\sqrt2\notin\Q(v)$, and adjoining it doubles the degree to sixteen.
In particular,
\[
 \Q\subset\Q(\sqrt5)\subset\Q(t)\subset\Q(v)
       \subset\Q(v,\sqrt2)
\]
is a tower of four quadratic extensions.
\end{proof}

\begin{remark}[A restriction on repeated Euler lifting]\label{rankfour:lift}
The Schur complement of the identity block of $\mathcal L(A)$ is
$2A-I$. Thus $\mathcal L(A)$ is positive definite exactly when
$2A-I$ is positive definite. This condition fails at the next lift of \eqref{rankfour:data}:
\[
 \det\mathcal L(A^{(4)})=-27,
 \qquad v_0^T(2A^{(4)}-I)v_0=-1,
 \qquad v_0=(-2,0,1,0)^T.
\]
Thus $(-v_0,v_0)$ is a negative direction for $\mathcal L(A^{(4)})$.
\end{remark}

\section*{A question in rank three}
\addcontentsline{toc}{section}{A question in rank three}
Does the degree of the positive point of a modular rank-three sum
admit a uniform bound without the independence hypothesis?
For isolated points Corollary~\ref{degree} gives such a bound.
In the remaining case Theorem~\ref{line} supplies a line in twist
coordinates along which every radial condition holds. The family
in Section~\ref{fam:section} shows that the radial conditions
alone allow degrees tending to infinity. For that family
Theorem~\ref{fam:nonmodularity} rules out every $k\ge3$ by
examining the first oscillating correction. Can one detect a
comparable obstruction on the other positive-dimensional fibres
of unbounded degree?

\section*{Author contributions and use of AI tools}
The author posed the problem and directed the work. Anthropic Claude
and OpenAI ChatGPT assisted with the development and checking of
mathematical arguments, examples and calculations, and with the
preparation and revision of the manuscript. The author takes
responsibility for the mathematical claims and submitted materials.

\section*{Funding and competing interests}
No external funding was received. The author declares no competing
interests.

\end{document}